\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=red,
  urlcolor=purple,filecolor=purple]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\U}{\mathcal U}
\newcommand{\Ss}{\mathcal S}

\newcommand{\htp}{\mathrm h}
\newcommand{\Lg}{\log_2}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\OO}{\mathcal O}
\allowdisplaybreaks
\hypersetup{pdftitle={Algebraic Independence at the Last Crossings of Collatz Trajectories},
  pdfauthor={Yakun Wang},
  pdfkeywords={Collatz map, algebraic independence, ultrapowers,
  Subspace Theorem, parity words, rational approximation}}
\title{\Large\bfseries\MakeUppercase{Algebraic Independence at the}\\
  \MakeUppercase{Last Crossings of Collatz Trajectories}}
\author{Yakun Wang\\[-2pt]\small\href{mailto:yakunw19@gmail.com}{\texttt{yakunw19@gmail.com}}}
\date{\small 28 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Which features of a Collatz trajectory's arithmetic history
survive rescaling? Over $O(H)$ shortcut steps from logarithmic
height $O(H)$, sample the last input at or below each
intermediate level. In an ultrapower of $\Q$, let $K$ consist
of elements of logarithmic height $o(H)$. Discard open
intervals whose intervening affine maps send an element of
$K$ into $K$. Also remove the discontinuities of the limiting
crossing-time function.

When the scaled minimum is zero and the scaled endpoint
positive, at least $1/\log_2 3$ of the levels below each
cutoff survive, and more at almost every cutoff. With a
minimum of $N+O(1)$ bits in $N$ steps, every relatively closed
survivor set occurs with the same linear profile and two odd
inputs per aligned triple.

Adjoin any fixed countable list of parameters to $K$. For
any product of $k$ finite atomless Borel measures on the
surviving set, almost every tuple gives $2k$ algebraically
independent inverse prefix coefficients over this field.
The $k$ states remain algebraically independent after further
adjoining powers of fixed primes with arbitrary integer
exponent sequences.

At scale $H=N$ for $N$ steps, count $k$-tuples of integer
levels avoiding sparse polynomial relations of bounded degree
under perturbations of levels and dates.
At tolerance $\beta$ each rational coefficient has logarithmic
height at most $\beta N$. Only state tests allow additional
powers of primes from a fixed finite list containing $2,3$.
Take the ultralimit of the count divided by $N^k$, then let
$\beta\downarrow0$. Without parameters, four terms suffice
for the $k$-th roots to recover the surviving width in bits
per step as $k$ grows. Three terms fail in general at every
fixed degree, yet force zero counts for large $k$ at fixed
positive tolerance.

The Lean~4 proofs cover all numbered results with the rational
Subspace Theorem and Newton--Puiseux as explicit inputs where
needed.%
\footnote{See \texttt{last-crossings} in \url{https://github.com/wyakun/collatz-papers}.}

\end{abstract}

\section{Results for finite trajectories}\label{sec:first}
At the end of a long rise, look back to the last time the
trajectory was at or below each intermediate level. A change
of one bit in the level can move this date by many steps.
A property shared by most dates may fail at every one of the
selected dates.

The constructions of the hyperreal and surreal numbers
suggested a question about long finite trajectories. Can a
scaling limit retain information about how a trajectory
reached a given state after a given number of steps?
We take real limits of normalized heights while retaining
states and the coefficients of inverse prefix maps in an
ultrapower of $\Q$. We test algebraic independence separately
for these two families of observations.

The limiting height profile alone cannot determine the answer.
Even with two odd inputs in every aligned triple, the same
linear profile can occur with every intermediate level surviving
or with none surviving (Theorem~\ref{th:prescribe}).

We begin with a finite question. How many tuples of observations
escape all short polynomial descriptions, even if we allow
errors in the observations' dates? The equations may vary from
tuple to tuple but must share one list of auxiliary parameters.
Algebraic independence enters in the limit. Each finite tuple
of integers by itself satisfies polynomial equations over $\Q$.

\paragraph{The sampling rule.}
Let $n_{i+1}=T(n_i)$ for a positive integer $n_0$, where
\[
     T(2m)=m,\qquad T(2m+1)=3m+2 .
\]
Write $H(n)=\Lg(n+1)$, $\gamma=\Lg3$. An odd step gains exactly
$\gamma-1$ bits, and no step loses more than one bit. In a
window of $N$ steps write $H_i=H(n_i)$. For a real bit level
$\min_{0\le i\le N}H_i\le m<H_N$, its last crossing date is
\[
              J_m=\max\{i\le N:H_i\le m\}.
\]
Thus $J_m<N$, the step at $J_m$ is odd, and every later
height through time $N$ exceeds $m$. Since $\gamma-1<1$,
different integer levels have different last crossings.

For example, start at $7$ and take eight steps. The states are
\[
    7,\ 11,\ 17,\ 26,\ 13,\ 20,\ 10,\ 5,\ 8 .
\]
At time $5$ the endpoint is $20$. The crossings at bit heights
$3.1$ and $4$ are at dates $0$ and $4$. Extending to time $8$
changes the last crossing at $3.1$ to date $7$, and $4$ is now
above the endpoint. The horizon is part of the sampling rule.

\paragraph{The two observations.}
Unspecified logarithms are natural. Put $\htp(a/b)=\log\max(|a|,b)$
for a reduced rational with $b>0$. Write $u_i$ for the number
of odd inputs before $i$ and put
\[
             x_i=2^i/3^{u_i},\qquad s_i=x_i n_i-n_0 .
\]
The state $n_i$ and the inverse prefix pair $(x_i,s_i)$
are the two observations at date $i$. For example,
$T(7)=T(22)=11$. After one step the two trajectories have
the same state and the same step count. Their inverse prefix
pairs are $(2/3,1/3)$ and $(2,0)$, respectively. The maps
$y\mapsto(2y-1)/3$ and $y\mapsto2y$ recover the two different
starting values from $11$.

We must distinguish the two families since the combined
observations at any two dates satisfy
$x_i n_i-s_i=x_j n_j-s_j$. The pair depends only on the first
$i$ parity bits. Indeed the two single-bit maps above generate
all the pairs. For words $V,W$ the rule is
\begin{equation}\label{eq:product}
           x_{VW}=x_Vx_W,\qquad s_{VW}=s_V+x_Vs_W .
\end{equation}
The inverse word map is $y\mapsto x_Wy-s_W$. Its coefficients
and those of its inverse have height $O(|W|)$ by multiplication
of fixed two by two matrices.

\paragraph{Tests and perturbations.}
Fix integers $k,d,M\ge1$, $s\ge0$, and a finite prime list
$\mathcal P$. Take arbitrary common parameters $\mathbf b\in\C^s$.
A test on $k$ states is a polynomial
\begin{equation}\label{eq:test}
 \sum_{\nu=1}^m c_\nu U_\nu
       \mathbf b^{\alpha_\nu}\mathbf Y^{\delta_\nu},
 \quad m\le M,\quad |\alpha_\nu|,|\delta_\nu|\le d,\qquad
 c_\nu\in\Q^\times ,
\end{equation}
where $U_\nu$ is a product of powers of primes in $\mathcal P$
with arbitrary signed integer exponents. A test on $k$ pairs
uses the $2k$ coordinates and requires $U_\nu=1$. We require
nonnegative multi-indices, with total degrees as indicated.
The term bound and the height bound on each rational coefficient
apply to the displayed expansion. Repeated observation monomials
are allowed. After substituting $\mathbf b$, we collect like terms
to check that the resulting polynomial in the observations is
nonzero. The tests can be chosen after seeing the observations.

For a window of $N$ steps call an ordered tuple of distinct
indices in $[0,N)$ robust at tolerance $\beta\ge0$ if neither test
with $\htp(c_\nu)\le\beta N$ vanishes, even after independent
moves of the indices by at most $\beta N$ steps within $[0,N)$.
The tests are applied to every resulting tuple, including
any with coincident dates. In the lower bounds below we can
in fact keep the dates distinct throughout the allowed moves.
Write $z_+=\max(z,0)$.

\begin{theorem}[Finite windows]\label{th:shortfinite}
Fix the test data $k,d,M,s,\mathcal P$ and $0<\epsilon<1$.
For every $\tau>0$ there are $\beta>0$ and $N_0$ such that
the following bounds hold for every window of $N\ge N_0$ steps
and every common parameter vector in $\C^s$.
\begin{enumerate}
\item \emph{Sampling by level.}
For $\min_{0\le i\le N}H_i\le a<b\le H_N$, at least
\[
                         (b/\gamma-a-\tau N)_+^k
\]
ordered $k$-tuples of integers in $(a,b)$ give robust tuples
of last crossing dates. We may require each level $m$ to satisfy
$[m-\beta N,m+\beta N]\subset(a,b)$ and independently replace
$J_m$ by any date in $[J_{m-\beta N},J_{m+\beta N}]$ before
the allowed moves. For part~1 alone the constants can be chosen
independently of $\epsilon$.
\item \emph{Sampling by date.}
If $H_0\le(1-\epsilon)N$ and
$H_N\ge(\gamma-1)\epsilon N$, at least
\[
                    (\epsilon/\gamma-\tau)_+^k N^k
\]
ordered $k$-tuples of dates in $[0,N)$ are robust.
\end{enumerate}
\end{theorem}

The number of parameters is fixed before $N$ grows. The
bounds and thresholds are uniform in the vector, but the
tuples counted may depend on it. A lower bound $L^k$ on the
number of tuples need not give $L$ positions all of whose
distinct $k$-tuples work. For $k,M\ge2$, two dates at distance at most
$2\lfloor\beta N\rfloor$ may be moved to the same date,
where the test $Y_1-Y_2$ vanishes.

The interval version tolerates errors of at most $\beta N$
in every measured bit length used to select a date. Indeed
the last date selected using the noisy data lies between the
two extreme crossings. The input at the selected date can be
even. The tests still use the actual observations.

The general level bound becomes positive only for a sufficiently
large rise.
We make no assertion about the existence of arbitrarily long
rises in that range. The second part applies, for
example, to $n_0=2^{\lfloor3N/4\rfloor}-1$ and $\epsilon=1/4$
for large $N$. The first $\lfloor3N/4\rfloor$ steps are odd
and subsequent steps lose at most one bit each. At the boundary
$n_0=2^N-1$ we have $n_i=2^{N-i}3^i-1$ through time $N$.
Each state then has a three-term description using $2,3$.
The same example reaches $H(n_N)=\gamma H(n_0)$ from a minimum
at the start, explaining the threshold in part 1.

\paragraph{Starts near odd powers.}
There is an improvement for starts $n_0=m_0^N+O(1)$ with
fixed odd $m_0>1$. For these starts take $a$ to be the minimum
bit length in part 1. Then one may replace $b/\gamma-a$ by
$(b-a)/\gamma$. In particular a linear rise from the minimum
suffices, if it occurs. For the same starts the count in
part 2 can be replaced unconditionally by
$(1/\gamma-\tau)_+^k N^k$, dropping both endpoint conditions.
This applies, for example, to $3^N-1$ for every sufficiently
large $N$. Both improvements also hold with a shift
$n_0=m_0^N-c_N$ where $|c_N|\le m_0^{(1-\rho)N}$ for
fixed $\rho>0$ and $c_N$ is a sum of a bounded number of
signed products of fixed primes with nonnegative exponents
bounded by $C N$. For example one can use $3^N-2^N$.
The constants may depend on all the fixed data of the start.

\paragraph{Which levels survive?}
Theorem~\ref{th:shortcross} identifies an open set of
exceptional levels by a condition on the intervening parity
words. It counts the gain from even steps inside those
intervals, including steps in excursions skipped by the
sampling rule. Off this open set and a countable set of jumps,
almost every tuple gives algebraic independence for the states
and, separately, for the prefix coordinates.

Theorem~\ref{th:exact} recovers the surviving width in bits
per step from the minimum counts over parameter vectors.
Allow powers of $2$ and $3$ and take $M\ge3$. First take a
window ultralimit and then send the tolerance to zero. For
fixed $k$, increasing the number of parameters gives the
$k$-th power of the width. With four terms available, one
can use no parameters at all and take $k$-th roots as $k$
grows. Four is the smallest term bound that works in general
without parameters. In Theorem~\ref{th:three}, three terms
give the full width of a band in which no level survives.
At fixed positive tolerance, however, three terms already
make both growth limits zero.

Corollary~\ref{cor:speed} gives a finite test on parity words.
At the other extreme, Theorem~\ref{th:prescribe} realizes every
relatively closed set of surviving levels with two odd inputs in
every aligned triple. In particular, for each $z\in[0,1]$ there
are such windows in which the minimum robust fraction over just
one parameter tends to $z^k$, even at zero tolerance for a
fixed three-term test format.

\paragraph{Sampling by time.}
The coefficient height can also be
measured relative to the smallest observed bit length. This
allows the last state to be small. Theorem~\ref{th:shortcycles}
gives a lower limiting proportion $\gamma^{-k}$ on each of
the shortcut and odd clocks, for distinct inputs starting
at $o(N)$ bits. When the final height is also $o(N)$, at
least one of the clocks gives the larger base
$\gamma/(2\gamma-1)$ in each window, up to a vanishing error.
The ordinary map, which sends odd $n$ to $3n+1$, gives a third
base exceeding $1/\gamma$ in this case. Both improvements
follow from Corollary~\ref{cor:clocks}.
These assertions apply in particular to any sequence of
primitive positive cycles of increasing length read from a
minimum. They imply no existence or finiteness assertion
for such cycles.

\paragraph{Background and method.}
The small-coefficient argument in Section~\ref{sec:arith}
uses the rational Subspace Theorem \cite{Sch,Bilu} and the
method of enlarging the space of forms in moving-target
problems \cite{RV,GW}. Related work on Collatz words includes
the concentration estimate of \cite[Theorem~2]{LW} for a
fixed number of the longest groups of consecutive rising
odd steps. The fraction $1/\gamma$ already occurs there.
See also \cite{CM} for effective results on those groups.
For related uses of affine coordinates and the Subspace
Theorem see \cite{LWc,LAw}. In particular, the proof in
\cite{LAw} uses multiplication by slope monomials and a
minimum rule for unit sums. Results on repeated blocks
and filtered digit lists appear in \cite{LAr,LAf}.
Theorem~2 of \cite{LA} studies polynomial separation at
prescribed digit positions under shifted-power hypotheses.
We compare with integer targets in Proposition~\ref{prop:shortpower}.
These comparisons concern the distribution of rises and the
choice of observations. The proofs below are independent of the
Collatz estimates just cited.

\paragraph{Guide to the proof.}
A reader interested in sampling can start with
Theorem~\ref{th:shortcross} in Section~\ref{sec:cross} and
then turn to Sections~\ref{sec:applications} and~\ref{sec:examples}.
The first arithmetic question is how small an integral
generator of a proper finite extension of the prime-power
field can be, with integrality as in Section~\ref{sec:gap}.
Section~\ref{sec:gap} answers this by counting monomials
and differentiating in independent prime-power variables.
Second, what happens when a common polynomial description
recurs at many dates? Section~\ref{sec:cross} reduces such
dates to classes of intercepts. A basis exchange charges
each intervening interval at most once, including when
their intercepts are dependent. At the last crossings a
monomial separation argument identifies the exceptional
intervals exactly. The sampling thresholds are ineffective.

Table~\ref{tab:samples} gives lower bounds for $k$-th roots.
For fractions the denominator is the $k$-th power of the
sample size.
\begin{table}[ht]
\centering\small
\begin{tabular}{@{}llll@{}}
\toprule
Sample and hypothesis & Quantity & Root bound & Result\\
\midrule
Integer levels in $(a,b)$ & count & $(b/\gamma-a)_+$ & \ref{th:shortfinite}\\
Dates under the endpoint bounds & count & $\epsilon N/\gamma$ & \ref{th:shortfinite}\\
Dates from $3^N-1$ & count & $N/\gamma$ & \S\ref{sec:first}\\
$D\supseteq R$, $H_0=o(N)$ & fraction & $1/\gamma$ & \ref{th:shortcycles}\\
Both ends small, better clock & fraction & $\gamma/(2\gamma-1)$ & \ref{cor:clocks}\\
Both ends small, ordinary map & fraction & $1-2(\gamma-1)/(\gamma(\gamma+1))$ & \ref{cor:clocks}\\
\bottomrule
\end{tabular}
\caption{Lower bounds up to losses of $\tau N$ for counts
and $o(1)$ for fractions, after taking roots. In the last three
rows the shortcut inputs are distinct and $\beta\to0$.
We then use the minimum original height in each tuple for the
coefficient allowance. In row four, $R$ consists of dates
$i<N$ with $n_i,n_{i+1}$ both odd. The last two rows require
$H_0,H_N=o(N)$. The better clock is the better of the shortcut
and odd samples.}
\label{tab:samples}
\end{table}

\section{Rational sequences and the Subspace Theorem}\label{sec:arith}

Fix a nonprincipal ultrafilter $\U$ on the positive integers and
a positive scale $H=[H_j]$ tending to infinity along $\U$.
The scale $H$ without an argument is distinct from the bit
length function $H(n)$. Brackets denote classes of sequences,
and equality and inequalities of these classes are understood
on a set in $\U$. Write ${}^*\C$ for the complex ultrapower.
Inside the ultrapower ${}^*\Q$ put
\[
 L=\{[z_j]:\htp(z_j)=O_\U(H_j)\},\qquad
 K=\{[z_j]:\htp(z_j)=o_\U(H_j)\}.
\]
Both are fields by the height inequalities. Integers in
these fields mean classes represented by integers. The field $K$ is
relatively algebraically closed in ${}^*\Q$. Indeed a polynomial
relation has fixed degree. Clear denominators of its coefficients
and divide out a common power of the variable. At a nonzero rational
root the numerator and denominator are bounded by the resulting
constant and leading coefficients. For a polynomial over $K$ these
bounds have logarithms $o_\U(H_j)$. The same argument with $O_\U$
applies to $L$.

For each place $v$ of $\Q$, define on $L^\times$
\[
 w_v(z)=\lim_\U -H_j^{-1}\log|z_j|_v .
\]
These finite real valuations are trivial on $K^\times$.
At infinity the extra $\log 2/H_j$ in the triangle inequality
disappears. We put $w_v(0)=+\infty$.
For a finite set $\Ss$ containing $\infty$, call $z\in L^\times$
a unit at this scale outside $\Ss$ if
\[
 E_\Ss(z_j)=\sum_{\ell\notin\Ss}|\log|z_j|_\ell|=o_\U(H_j).
\]
For such elements $\sum_{v\in\Ss}w_v(z)=0$, and all these values
vanish exactly when $z\in K^\times$. The latter assertion follows
from the height formula.

\begin{lemma}[Change of basis]\label{lem:transport}
Suppose $z_1,\ldots,z_l\in L$ are independent over $K$.
For each $v\in\Ss$ let $b_{v,1},\ldots,b_{v,l}$ be a $K$-basis
of their span. Then
\begin{equation}\label{eq:transport}
 \sum_{v\in\Ss}\sum_{i=1}^l w_v(b_{v,i})
 \le l\,\lim_\U\frac{1}{H_j}
         \sum_{\ell\notin\Ss}\log\|\mathbf z_j\|_\ell ,
\end{equation}
where the norm is the maximum of the coordinate absolute values.
\end{lemma}
\begin{proof}
The normalized sum on the right is bounded, by the heights of the
coordinates for an upper bound and by any one coordinate for a
lower bound. Suppose there is a strict reverse inequality.
Let $B_t$ be the $\Q$-span of the monomials in the finitely
many change-of-basis coefficients with each exponent at most
$t$, and $b_t=\dim_\Q B_t$. For $r$ coefficients we have
$1\le b_t\le(t+1)^r$, so $\liminf b_{t+1}/b_t=1$.
With a rational basis $(g_a)$ of $B_{t+1}$ form the vector with
coordinates $g_a z_i$, of dimension $D=lb_{t+1}$. These elements
are independent over $\Q$. For each $v$ multiply the $b_{v,i}$ by
a rational basis of $B_t$. The resulting $lb_t$ elements are
independent over $\Q$ and are values of fixed rational linear forms
on the enlarged vector. Complete to $D$ independent forms by
coordinate projections.

At $v$ the first forms have sum of valuations
$b_t\sum_i w_v(b_{v,i})$. The remaining sum is bounded in absolute
value by $l(b_{t+1}-b_t)\max_i|w_v(z_i)|$. The normalized outside
cost for the enlarged vector is unchanged in the limit, since its
local norm is the old norm times $\max_a|g_a|_\ell$ and $g_a\in K$.
Choose $t$ once with $b_{t+1}/b_t$ sufficiently close to one.
The strict reverse inequality persists for the enlarged vector
with factor $D$ in place of $l$. More explicitly, if the
original excess is $e_0>0$ and the original outside limit is $A$,
the new excess is at least
\[
 b_t e_0-l(b_{t+1}-b_t)
            \left(|A|+\sum_{v\in\Ss}\max_i|w_v(z_i)|\right).
\]
The choice of $t$ precedes the limit along $\U$.

After primitive integral scaling, the log product of these forms
over $\Ss$ equals the unscaled log product plus $D$ times the
outside log norm sum, by the product formula. It is at most
$-cH_j$ for a fixed $c>0$ along $\U$, while the logarithmic
projective height is $O_\U(H_j)$. We use the rational case
of Schlickewei's theorem as stated in \cite[Theorem~2.3]{Bilu}.
For a quantitative number field version see \cite{Sch}.
For $D$ independent rational forms at each place of $\Ss$
it puts the nonzero integer solutions of
\[
        \prod_{v\in\Ss}\prod_{a=1}^D|L_{va}(X)|_v
                              <\|X\|_\infty^{-\delta}
\]
in finitely many proper rational subspaces for every fixed
$\delta>0$ and $D\ge2$. Choose $\delta$ small in terms of $c$
and the projective height bound. In dimension one the primitive vector is
$\pm1$ and the product is a fixed positive constant, excluding
the exponential upper bound. In larger dimension a single subspace contains
the vectors along $\U$, contradicting rational independence.
\end{proof}

\begin{lemma}[Monomials]\label{lem:monomials}
Units at this scale outside $\Ss$ in distinct classes modulo
$K^\times$ are linearly independent over $K$. On any linear
combination of such units with nonzero coefficients in $K$,
each $w_v$, $v\in\Ss$, takes the minimum of their values.
\end{lemma}
\begin{proof}
In a minimal relation each proper subset is independent. At each
$v$ omit one term of smallest valuation to obtain a basis of the
span. The sum in \eqref{eq:transport} is then minus the sum of
the minima. This is strictly positive, since any one term has
sum zero and the valuation vectors are distinct. The outside
cost is zero in the limit. This proves independence.
For the second assertion replace, at just one place, a term of
minimum valuation by the combination. Any strict increase gives
the same contradiction.
\end{proof}

\subsection{Removing the size restriction on exponents}
Write $K_H,L_H$ for the fields $K,L$ at scale $H$.
For a finite set $\Ss$ containing $\infty,2,3$ set
\[
 \begin{split}
 B_{H,\Ss}&=K_H(p^a:p\in\Ss\text{ finite},\
              a\in{}^*\Z,\ |a|=O_\U(H)),\\
 \widehat B_H&=K_H(p^a:p\text{ any standard prime},\
              a\in{}^*\Z).
 \end{split}
\]
The latter field is taken in ${}^*\Q$ with no size restriction.
A rational product of finitely many of the indicated prime powers
will be called a prime-power product. The primes in one expression
form a fixed finite set. Exponents alone vary along the ultrafilter.

\begin{lemma}[Unrestricted exponents]\label{lem:unrestricted}
Prime-power products in distinct classes modulo $L_H^\times$
are linearly independent over $L_H$. For $y\in L_H$, algebraicity
over $\widehat B_H$ is equivalent to algebraicity over some
$B_{H,\Ss}$. The latter can be taken with just the primes used
in a given equation, together with $2,3,\infty$.
\end{lemma}
\begin{proof}
In a minimal relation divide by one of the products and let $M$
be the maximum of the logarithmic heights of all resulting
products, one of which is $1$. We have $H=o_\U(M)$. The
coefficients are in $K_M$. Group terms in the same class modulo
$K_M^\times$. There are at least two classes by the definition
of $M$. All these products have height $O_\U(M)$ and
outside cost zero for a single finite set of places.
Lemma~\ref{lem:monomials} at scale $M$ forces each group
to give a relation, contradicting minimality.

Clear denominators in an equation over $\widehat B_H$. Group
the product terms of its coefficients modulo $L_H^\times$.
The ratios within one group have all exponents $O_\U(H)$
after like primes are collected. Independence shows that each
group gives an equation for $y$, and at least one of these is
nonzero as a polynomial. This proves the claim.
\end{proof}

Put $B=\bigcup_\Ss B_{H,\Ss}$ and let $B'$ be its relative
algebraic closure in $L$. The same grouping shows that for
tuples in $L$ independence over $B$ and over $\widehat B_H$
are equivalent. We shall have to adjoin arbitrary parameters
as well. These are handled by a separate argument.

\section{Integral elements and a gap in finite extensions}\label{sec:gap}

For $z\in L^\times$ put $\bar h(z)=\lim_\U\htp(z_j)/H_j$,
and let $e(z)$ be the part of the denominator outside the
standard places, defined by the iterated limit
\[
   e(z)=\lim_{\Ss\uparrow\mathcal V}\lim_\U
        H_j^{-1}\sum_{p\notin\Ss}\log^+ |z_j|_p
       =\bar h(z)-\sum_{v\in\mathcal V}(-w_v(z))_+ .
\]
Here $\mathcal V$ is the set of standard places and finite sets
$\Ss$ contain infinity. Set $e(0)=\bar h(0)=0$.
The formula follows by subtracting a finite sum from the height.
For $z\ne0$, the height formula also gives
$\sum_{v\in\mathcal V}|w_v(z)|\le2\bar h(z)$. Write
\[
 \OO=\{z:e(z)=0\},\qquad R_F=F\cap\OO
 \quad(K\subseteq F\subseteq L).
\]
The ring $\OO$ contains $K$ and the integers of $L$ and is
integrally closed in $L$. Indeed, at each outside prime, the
log denominator of a root of a monic polynomial is bounded by
the sum of those of the coefficients. The same estimate for
sums and products proves the ring assertion. Apply these
inequalities to representatives before taking either limit.
For example, at an outside prime $p$ a monic equation
$z^d+\sum_{i<d}a_i z^i=0$ with $|z|_p>1$ gives
$|z|_p^{d-i}\le |a_i|_p$ for some $i<d$. This explains
why the degree does not enter the denominator bound.
For $0\ne z\in\OO$ write
\[
        \lambda(z)=e(1/z)=-\sum_v w_v(z)\in[0,\bar h(z)] .
\]
Set $\lambda(0)=0$. If $z\in\OO$ and all $w_v(z)\ge0$, then
$z\in K$. We shall use the following consequence of
Lemma~\ref{lem:transport}. For a fixed finite list in $\OO$,
choose at each $v$ a basis of its $K$-span from the list.
Then
\begin{equation}\label{eq:integralbasis}
                \sum_v\sum_{Y\text{ in the basis at }v}w_v(Y)\le0 .
\end{equation}
Use one of the bases as the original vector. The outside cost
is bounded above by the sum of its denominator costs, which
tends to zero as $\Ss$ increases. The sum on the left converges
absolutely because the list is finite.

Call prime-power products in $L$ bounded products. Their classes
modulo $K^\times$ form a rational vector space $\Gamma$ in
multiplicative notation. There is no torsion by the valuation
vectors. To divide by a positive integer, round each exponent
after division, leaving a bounded correction in $K^\times$.
Every finitely generated subgroup is free abelian. Lifts of a
basis are algebraically independent over $K$ by
Lemma~\ref{lem:monomials}.

\begin{lemma}[Integral dependence]\label{lem:unit}
The ring $R_B$ consists of finite $K$-linear combinations of
bounded products. If $z\in B'\cap\OO$, the monic minimal
polynomial of $z$ over $B$ has coefficients in $R_B$.
For every nonzero $z\in B'$ and every standard place $v$,
all the $B$-conjugates of $z$ have value $w_v(z)$ in any
extension to an algebraic closure of $B$ of the valuation
on $B'$.
\end{lemma}
\begin{proof}
First take $z\ne0$ in $B'\cap\OO$. Choose lifts
$\mathbf x=(x_1,\ldots,x_s)$ as above so that $K(\mathbf x)$
contains the coefficients of the monic minimal polynomial.
It stays minimal over this smaller field. Represent it after
clearing denominators by a primitive polynomial
$P(\mathbf X,Y)$ over $K[\mathbf X]$, of $Y$-degree $b$ and
partial $X_i$-degrees $d_i$. Put
\[
 \omega_v=\min_{(\alpha,j)\in\operatorname{supp}P}
          (w_v(\mathbf x^\alpha)+j w_v(z)),\qquad
 \sigma=\sum_v w_v(z).
\]
In the box $\mathbf x^\alpha z^j$, $0\le\alpha_i<n$,
$0\le j\le l$, take $l\ge b$ and $n>d_i$ for all $i$.
All $K$-relations are spanned by the translates
$\mathbf X^\beta Y^hP$ with $0\le\beta_i<n-d_i$,
$0\le h\le l-b$. Indeed, after identifying $\mathbf X$ with $\mathbf x$,
minimality gives divisibility over $K(\mathbf X)$. Gauss's
lemma gives polynomial divisibility, and partial degrees add
under multiplication.

At each place order the monomials by increasing valuation
with lexicographic tie breaking. This order is invariant under
translation, so the first terms of the translates are distinct
and eliminating these pivots leaves a basis. Arbitrary choices
among tied terms could fail. For example the middle terms of
$1+Y+Y^2$ and $Y+Y^2+Y^3$ give the singular two by two
minor of ones. The full box has total value
$n^s\binom{l+1}2\sigma$ summed over all places. The pivot for
$(\beta,h)$ contributes $\sum_v\omega_v+h\sigma$, because
each bounded product has total value zero. Thus
\eqref{eq:integralbasis} gives
\[
 n^s\binom{l+1}2\sigma
 \le\prod_i(n-d_i)
    \left((l-b+1)\sum_v\omega_v+\binom{l-b+1}2\sigma\right).
\]
Divide by $n^s$ and let $n\to\infty$ with $l$ fixed. On
subtracting the second triangular number we obtain
\[
  b\left(l-\frac{b-1}{2}\right)\sigma
               \le (l-b+1)\sum_v\omega_v .
\]
Here the difference is
$\binom{l+1}{2}-\binom{l-b+1}{2}$.
Dividing by $l$ and letting $l\to\infty$ now gives
$b\sigma\le\sum_v\omega_v$.
Any term of $Y$-degree $b$ gives the opposite inequality,
hence minimizes at every place. Two such terms would have
quotient in $K$ by their identical valuations. Thus the top
coefficient is a monomial. Dividing by it gives the asserted
integrality and, for each coefficient $a_j$ of the monic
polynomial,
\[
                      w_v(a_j)\ge(b-j)w_v(z).
\]
The degree-one case proves the description of $R_B$, the
reverse inclusion following from the ring property.

No root can have smaller value than $z$, since its highest
power would then dominate. For arbitrary $z\in (B')^\times$
choose a common $0\ne c\in R_B$ such that $cz,c/z$ are both
integral over $R_B$, by clearing the two monic equations.
This is possible since $B=\operatorname{Frac} R_B$. They are
in $\OO$. The two lower bounds in the same valuation extension
give opposite inequalities for each conjugate of $z$.
\end{proof}

\begin{lemma}[Gap for generators]\label{lem:algshort}
Let $B\subseteq E\subseteq B'$ be a fixed finite extension.
There is an $\eta_E>0$ such that
\[
          z\in R_E,\quad \lambda(z)<\eta_E
                                  \quad\Longrightarrow\quad z\in B .
\]
In particular this holds with $\bar h$ in place of $\lambda$.
\end{lemma}
\begin{proof}
There are finitely many intermediate fields by separability.
If the assertion fails, replace $E$ by one of these intermediate fields, of degree greater than
one over $B$, generated by integral elements $z$ with arbitrarily small
$\lambda(z)$, each a simple generator. Put $d=[E:B]$.

\paragraph{Preservation of integrality by derivations.}
For any rational linear functional $\chi:\Gamma\to\Q$ use
the $K$-derivation $D$ on $B$ given on bounded products by
$D(U)=\chi([U])U$. Changing the lift of a class only scales it by a constant
in $K^\times$. Lemma~\ref{lem:monomials} gives a well-defined
operator on sums, additivity of $\chi$ gives the product rule,
and the quotient rule extends it to the fraction field. It preserves
$R_B$ by Lemma~\ref{lem:unit} and extends uniquely to $E$.
We show that it preserves $R_E$.

Take any such generator $z$ with monic minimal polynomial
$P$, and put $t=P'(z)\ne0$. By Lemma~\ref{lem:unit} and its
coefficient estimates, $t\in R_B[z]$ and
$w_v(t)\ge(d-1)w_v(z)$ for every $v$, whence
\[
              0\le\lambda(t)\le(d-1)\lambda(z).
\]
For each $y\in R_E$ we have $ty\in R_B[z]$. Indeed in a
normal closure form
\[
        \sum_{\sigma}\sigma(y)
             \prod_{\tau\ne\sigma}(X-\tau(z)),
\]
where $\sigma,\tau$ run over the $B$-embeddings of $E$.
The coefficients are integral over $R_B$ and fixed by the
Galois group, so they lie in $R_B$, which is integrally
closed in $B$. The value at $z$ is $ty$.

Differentiating $P(z)=0$ gives $tDz=-(DP)(z)\in R_B[z]$,
with $D$ acting on the coefficients of $P$. Thus
$tD(u)\in R_B[z]$ for every $u\in R_B[z]$. Apply this to
$ty$ and $t$ to get $t^2Dy=tD(ty)-ytD(t)\in R_E$. Hence
\[
 e(Dy)\le e(t^2Dy)+2e(1/t)=2\lambda(t)\le 2(d-1)\lambda(z).
\]
As the generator $z$ varies, $D$ on the fixed field $E$ is
unchanged by uniqueness. Thus for fixed $y$ we can let
$\lambda(z)$ tend to zero to obtain $Dy\in R_E$.

\paragraph{Finite-dimensionality in independent variables.}
Fix an integral primitive element $y$ of $E/B$ and independent
lifts $\mathbf x$ for its equation as in Lemma~\ref{lem:unit}.
Write $F=K(\mathbf x)$, $E_0=F(y)$. We have
\[
           R_B\cap F=K[x_1^{\pm1},\ldots,x_s^{\pm1}].
\]
This is the degree-one case of the box argument above,
applied over $F$ with these particular variables. The leading
coefficient of the primitive equation is a monomial.

Choose functionals giving the coordinate forms on the span
of the $[x_i]$, and extend to $\Gamma$. The corresponding
$D_i$ restrict on $F$ to $x_i\partial/\partial x_i$. They preserve $E_0$ by implicit differentiation. Their commutator
is a derivation zero on $F$, so it vanishes on $E_0$.
Put $R_0=E_0\cap\OO$. For each fixed $z\in R_0$ and $i$, all
\[
      \Tr_{E_0/F}(y^jD_i^n z),\qquad 0\le j<d,\quad n\ge0,
\]
are Laurent polynomials over $K$. Indeed $y$ has the same
degree $d$ over $F$ and $B$. The argument for
Lemma~\ref{lem:unit} over $F$ gives Laurent coefficients in
the minimal equation of any element of $R_0$. Its trace
is an integer multiple of the negative of the next-to-leading
coefficient. Apply this to $y^jD_i^n z\in R_0$.

We bound the exponents of each $x_h$, uniformly in $n$.
Let $k$ be an algebraic closure of $L$. For each sign
$\varepsilon=\pm1$, embed $F$ into $k((T))$ by
\[
             x_h\longmapsto x_hT^\varepsilon,\qquad
             x_a\longmapsto x_a\quad(a\ne h)
\]
over $K$. This keeps the original variables in the coefficient
field, so terms of the same $T$-order in a Laurent polynomial
cannot cancel. In the monic equation for $y$, scale the unknown by a
common denominator of the coefficients to obtain a monic
equation over
$k[[T]]$. The transformed equation is separable over $k((T))$,
since its discriminant is nonzero. By Newton--Puiseux
\cite[Theorem~1.9]{NP}, after $T\mapsto T^m$ for some $m>0$
this equation splits over $k[[T]]$. Dividing back gives all
$d$ embeddings of $E_0$ over the ramified copy of $F$ and
therefore the Laurent expansions of $y,z$ on every branch.

On this copy of $F$ the operator $D_h$ is
$(\varepsilon/m)T\,\partial/\partial T$. For $i\ne h$ extend
$D_i$ from $F$ to $k$ using a transcendence basis and
separability, and let it act on the coefficients, fixing $T$.
In particular it kills the coefficient $x_h$. Uniqueness on
separable algebraic extensions gives the prescribed action
on each branch. Both operations preserve supports in the sense
of inclusion and cannot decrease the order.
If all images of $y,z$ have orders at least $-M$, $M\ge0$,
then the trace, a sum of $d$ conjugate products, has order
at least $-dM$. Each nonzero term of exponent vector $\alpha$
in the Laurent polynomial for the trace contributes to the
nonzero coefficient at order $\varepsilon m\alpha_h$.
The two signs bound $\alpha_h$ on both sides. Doing this for
all $h$ gives a fixed finite box for all the traces.
By nondegeneracy of the trace pairing, the map
$u\mapsto(\Tr_{E_0/F}(y^j u))_{0\le j<d}$ is injective.
Its values on $D_i^n z$ belong to $d$ copies of a fixed
finite-dimensional Laurent polynomial space. Thus the
$K$-span of the iterates is finite-dimensional.

\paragraph{Recovering the generator.}
Expand at $x_i=0$. On the cyclic space spanned by the
$D_i^n z$, extraction of a nonzero coefficient of weight
$r\in\Q$ gives, after composition with a $K$-linear functional
nonzero on that coefficient, an eigenvector of the dual
operator with eigenvalue $r$. A finite-dimensional operator
has only finitely many eigenvalues. Hence the expansion of
$z$ has finite support in this variable.

For two distinct weights $r,s$ in the support, both
$(D_i-r)z$ and $(D_i-s)z$ have strictly smaller support.
Their difference is $(s-r)z$. By induction $z$ is a sum of
eigenvectors, and they still lie in $R_0$. Any eigenconditions
for other $D_j$ survive both operations by commutativity.
Apply this argument successively to $y$ and its summands
for all the variables.
For a nonzero summand $u$ with eigenvalues $r_i$, take
$N\ge1$ with all $Nr_i$ integral. Then
\[
                    u^N\prod_i x_i^{-Nr_i}\in R_0
\]
is killed by every $D_i$. The Laurent coefficients of its monic
minimal equation over $F$ are killed by all $D_i$ as well, by
differentiation and minimality. Only the constant monomial has
this property, so the coefficients are in $K$. Relative algebraic
closedness puts the displayed element in $K$. The divisibility
of $\Gamma$ gives a bounded product $U$ with
$[U]^N=\prod_i[x_i]^{Nr_i}$. Thus $(u/U)^N\in K$ and $u/U\in K$.
Consequently $y\in B$, a contradiction. For $s=0$ this follows
directly from relative algebraic closedness.
\end{proof}

In particular, a fixed finite extension inside $B'$ admitting
integral bases of arbitrarily small normalized height is $B$
itself. Here a basis means a vector space basis consisting of
elements of $\OO$. The gap may depend on the field. We shall
apply it only after proving local constancy on a stratum of
fixed degree.

\section{The crossing theorem}\label{sec:cross}
Take $J=O_\U(H)$ steps of a shortcut
trajectory, with initial log height $O_\U(H)$. For
$0\le t\le T_0=\lim_\U J/H$ use any index $I$ in $[0,J]$
with $I/H\to_\U t$, writing $x(t),s(t)$ for its prefix.
Put
\[
              p(t)=\lim_\U \log(n_I+1)/H .
\]
This is Lipschitz with slopes between $-\log2$ and
$\log(3/2)$. On a subinterval its minimum is the limiting
scaled minimum, by taking the ultralimit of minimizing dates.
Here and below a prefix at a real time is represented by
one such index, chosen once when several formulas refer to
the same time. Changing a representative changes a state by an invertible
affine map over $K$ and an entire prefix pair by an invertible
linear map over $K$, by \eqref{eq:product}. It changes an
intercept by addition of an element of $B$.

Put $h_0=\min p$ and $\theta=p(T_0)$. For $h_0<h<\theta$ define
\[
 I(h)=\max\{i\le J:\log(n_i+1)\le hH\},\qquad
 q(h)=\lim_\U I(h)/H .
\]
For $h_0<c<d<\theta$ write $(x_{cd},s_{cd})$ for the pair of
the word from $I(c)$ to $I(d)$. We include the input at the left
cut and exclude the one at the right cut. Define the open set
\begin{equation}\label{eq:shadow}
 U=\bigcup\{(c,d):h_0<c<d<\theta,\quad s_{cd}\in K+x_{cd}K\}.
\end{equation}
The condition says exactly that the forward affine map of
the word sends some rational in $K$ to another rational in
$K$. The affine map is evaluated without imposing parity
conditions on its rational input. Write $G$ for the complement
of $U$ in $(h_0,\theta)$ with the discontinuities of $q$ removed.
We call the points of $G$ surviving levels. The function $q$
is monotone, so the extra deletion is countable. We use $|E|$
for Lebesgue measure. Levels here are in natural logarithms,
so a bit level $m$ corresponds to $m\log 2/H$.

For $c<d$ let $e(c,d)$ be the limiting number of even inputs
from $I(c)$ to $I(d)$ divided by $H$. For $h_0\le a<b\le\theta$
write $\mathcal E(a,b)$ for the supremum of $\sum_i e(c_i,d_i)$
over finite families of closed intervals in $U\cap(a,b)$ with
disjoint interiors. The empty family is allowed.

\begin{theorem}[Last crossings]\label{th:shortcross}
Suppose $h_0<\theta$.
\begin{enumerate}
\item \emph{Measure.} For $h_0\le a<b\le\theta$,
\begin{align}
   |G\cap(a,b)|&\ge b/\gamma-a+(\log2)\mathcal E(a,b),
                                             \label{eq:gain}\\
   |q(G\cap(a,b))|&\ge (|q((a,b))|-a/\log2)/\gamma .
                                             \label{eq:crossrangemass}
\end{align}
The second inequality uses the actual range of crossing times,
excluding gaps at jumps. For each fixed $a$, we have
$|G\cap(a,b)|>b/\gamma-a$ for almost every $b\in(a,\theta)$.
In particular, when $h_0=0$, at least $1/\gamma$ of $(0,b)$
survives for every $0<b\le\theta$, and more survives for almost
every $b$. Equality requires $|U\cap(0,b)|=(1-1/\gamma)b$
and $e(c,d)=0$ on every closed subinterval of $U\cap(0,b)$.

\item \emph{Independence.} Fix any countable list $\mathbf b$
in ${}^*\C$ and $k\ge1$. For any product of $k$ finite atomless
Borel measures on $G$, almost every tuple in $G^k$ gives
both of the following conclusions.
\begin{itemize}
\item The $k$ states are algebraically independent over
$\widehat B_H(\mathbf b)$.
\item The $2k$ coordinates of the inverse prefix pairs are
jointly algebraically independent over $K(\mathbf b)$.
\end{itemize}
For each fixed list, every uncountable Borel subset of $G$
contains a Cantor set on which both conclusions hold for
\emph{every} finite tuple of distinct levels. Its image under
$q$ is also a Cantor set.

All these conclusions hold simultaneously for any dates
between the crossings at thresholds $hH\pm o_\U(H)$,
followed by independent moves of $o_\U(H)$ steps within
the window.

\item \emph{Maximality.} Inside one component of $U$, any two
distinct levels give dependent states and dependent pairs
over the respective fields, even without parameters.
More precisely, let $E\subseteq(h_0,\theta)$ be Borel.
At the exact crossings take $k=2$ and the empty parameter
list. If for every product of two finite atomless Borel
measures on $E$ the two independence conclusions in part~2
hold almost everywhere, then $E\setminus G$ is countable.
If they hold almost everywhere for Lebesgue measure on $E^2$,
then $E\setminus G$ is null.
\end{enumerate}
\end{theorem}

\subsection{Classes of times}
Use the two equivalence relations given by $s(t)-s(u)\in B$
and $s(t)-s(u)\in B'$, respectively. Write $B$-classes and
$B'$-classes for the resulting sets. A change of time origin
within the window preserves both relations by \eqref{eq:product},
since the common slope belongs to $B^\times$.

\begin{lemma}[Algebraic intercepts]\label{lem:timeclass}
For any countable list of parameters, the intercepts algebraic
over $\widehat B_H$ with this list adjoined occur in at most
countably many $B'$-classes. Each $B'$-class is Borel and is
a countable union of $B$-classes relatively closed in it.
\end{lemma}
\begin{proof}
We give one diagonal argument for two issues that arise with
arbitrary parameters. Dependence must be measurable in the
times, and algebraic values of a single observation must be
confined to countably many classes. The same argument will show
that only countably many times give $x(t)$ algebraic over $K$
with a fixed countable list adjoined.

\paragraph{Diagonals.}
Write $A={}^*\C$ and take a second ultrapower $D=A^{\mathbb N}/\U$.
We regard $A$ as the constant subfield in $D$. Represent
$z\in D$ by an array $(z_{ij})$ of complex numbers, with
$i$ the outer index. A diagonal is $[z_{d(j),j}]\in A$.
We say a property holds for typical $d$ if there is a countable
family of requirements such that every $d$ meeting them has
the property. Each requirement has the following form. For a
set $P$ of pairs with
\[
       \{i:\{j:(i,j)\in P\}\in\U\}\in\U
\]
require $(d(j),j)\in P$ along $\U$. Any countable collection
can be met. In column $j$ take a row meeting the longest initial
segment of the first $j$ requirements that can be met together.
For each fixed finite initial segment one row works along $\U$,
so the lengths tend to infinity along $\U$. A countable
conjunction of typical properties is typical, by taking the
union of their requirements. In particular, typical diagonals
respect changes of representatives, field
operations and nonvanishing for any prescribed countable
collection of elements and identities. They fix each prescribed
element of $A$.

For $F\subseteq A$ a subfield, let $D(F)$ consist of the
elements of $D$ whose typical diagonals belong to $F$.
This is a field. A finite list in $A$ linearly independent
over $F$ stays independent over $D(F)$, since taking a typical
diagonal of a nontrivial relation would contradict independence.
The same holds for algebraic independence by applying this
observation to monomials.

Let $F_0$ be $K$ or $\widehat B_H$, and put
\[
 M=D(F_0)\cap (F_0^{\mathbb N}/\U),\qquad P=M(A)\subseteq D .
\]
If $z=[z_i]\in D(F_0)$ is algebraic over $P$, then
$z_i$ is algebraic over $F_0$ along $\U$. Indeed, clear a
common denominator in the polynomial over $P$ and expand the
coefficients in finitely many elements of $A$ linearly
independent over $F_0$, with multipliers in $M$. Such an
expansion exists by taking a basis of the $F_0$-span of the
finitely many constants that occur after clearing. These basis
elements stay independent over $D(F_0)$. Hence each resulting
polynomial over $M$ vanishes at $z$ and at least one is nonzero.
Read this last equation at the outer indices, keeping a nonzero
coefficient. This proves the assertion.

\paragraph{Uniformity in the coefficients.}
Let $F=F_0(\mathbf b)$, where the list is countable. Cover
$F$ by countably many sets of coefficients, called formats,
such that any sequence within a single format gives an element
of $D(F)\cap P$. Begin with $K$ as one format. For $z_i\in L$
with $\bar h(z_i)\to0$, a typical diagonal belongs to $K$ by
requiring rational entries of height at most $H_j/r$ for
each fixed positive integer $r$. This applies in particular to
an arbitrary sequence in $K$. For $\widehat B_H$ also take
one set of powers for each fixed prime, since any diagonal
of such powers is again a power of that prime. Sequences in
these generating sets give elements of $M$. Take each parameter
as a singleton. Close the collection under the field operations
on sets, allowing only nonzero denominators. This gives the
required cover.

Fix a monomial support and one format for each coefficient
in a nontrivial relation over $F$. For $F_0=K$ use the slopes
$x(t)$ as variables, and for $F_0=\widehat B_H$ use the
intercepts $s(t)$. We may also subtract a fixed constant
from the latter. If tuples of times satisfying such relations
converge, the equations give a nontrivial relation in $D$
with coefficients in $D(F)\cap P$, by retaining a nonzero
coefficient position along $\U$. For $t_i\to t$ we have
\[
 \left[\frac{x(t_i)}{x(t)}\right]\in D(K)^\times,\qquad
 [s(t_i)-s(t)]\in D(\widehat B_H).
\]
In fact the ratio and the intercept difference divided by
$x(t)$ have normalized height $O(|t_i-t|)$ by
\eqref{eq:product}, and $x(t)\in\widehat B_H^\times$.
Thus the variables of the relation in $D$ differ from the
limiting observations by invertible coordinatewise affine
maps over $D(F)$. Independence at the limit over $F$ would
persist over $D(F)$, a contradiction. Consequently the closure
of each fixed set of failures lies in the dependence set.
Taking the countable union of these closures shows that the
dependence set is $F_\sigma$. In particular each $B'$-class
is Borel, by testing $s(t)-s(t_*)$ over $\widehat B_H$
and using Lemma~\ref{lem:unrestricted}.

For a single observation the relation in $D$ shows that the
displayed ratio or difference is algebraic over $P$, which
contains the limiting observation. By the assertion about $M$,
along $\U$ the individual ratios are algebraic over $K$ or the
differences are algebraic over $\widehat B_H$, respectively.
In the first case the ratios belong to $K$ and
$w_2(x(t_i)/x(t))=(t_i-t)\log2$ gives $t_i=t$. In the second
case $t_i$ is in the $B'$-class of $t$. Hence at every $t$
all sufficiently near occurrences of the fixed relation format
are in its class, using singleton classes for slopes. Otherwise
take a sequence approaching $t$ outside its class. Compactness
of $[0,T_0]$ gives only finitely many classes per format.
This proves both countability assertions.

\paragraph{Splitting a class by trace.}
In one $B'$-class fix $t_*$ and put $r_t=s(t)-s(t_*)$,
$E_t=B(r_t)$. For each $t$, all sufficiently close $u$ in
the class satisfy $E_t\subseteq E_u$. Otherwise take
$u_j\to t$ violating inclusion. Let $\pi_j$ be the trace
from $E_{u_j}(r_t)$ to $E_{u_j}$ divided by the degree.
The differences $r_t-\pi_j(r_t)$ are nonzero and take only
finitely many values, since each trace average uses a subset
of the fixed $B$-conjugates of $r_t$. Pass to one value
$\delta\ne0$.

Now $z_j=(r_t-r_{u_j})/x(t)$ belongs to $\mathcal O$, with
$\bar h(z_j)\to0$. By Lemma~\ref{lem:unit} all conjugates are integral over $R_B$
and have the same value at each place. Hence
$\delta/x(t)=z_j-\pi_j(z_j)$ is integral over $R_B$ and
belongs to $L$, so is in $\mathcal O$. At every standard
place its value is at least $w_v(z_j)\to0$, since nonzero
rational trace denominators have value zero. Thus $w_v(\delta/x(t))\ge0$ separately for every
standard $v$. Integrality in $\OO$ then gives $\delta/x(t)\in K$,
so $\delta\in B$. This forces $r_t\in E_{u_j}$, a contradiction.

For clarity, the bound on $\bar h(z_j)$ comes from an
intervening word of normalized length $|u_j-t|$. Its relative
intercept, or the intercept of its inverse, has only powers
of two and three in the denominator. This is also the
integrality assertion used above.

On the stratum $[E_t:B]=b$ the field $E_t$ is locally constant.
Only countably many fields arise by second countability.
For a fixed field, nearby members of this stratum have
$(r_t-r_u)/x(t)\in B$ by the small-height assertion of
Lemma~\ref{lem:algshort}. Thus there are only countably many
$B$-classes there, again by second countability. To see relative
closedness of one $B$-class, choose $t_*$ in it. At a limit
$t$ inside the $B'$-class, $E_t$ is contained in each
sufficiently near $E_u$ along the approaching class, hence
in $B$. This proves the lemma.
\end{proof}

\subsection{A simultaneous length estimate}
Assume throughout a subwindow that $\min p>0$, translating
the left end to zero. Let $\mathcal I$ be a finite family of
subintervals with disjoint interiors, each with endpoints in
one $B$-class, possibly different classes for different
intervals. Let $\mathcal J$ consist of the closed intervening
pieces, including end pieces.

\begin{proposition}\label{prop:shortpack}
On this window one has
\begin{equation}\label{eq:shortpack}
  \log2\sum_{I\in\mathcal I}|I|+w_2(n_J)
        \le p(0)+\sum_{[l,r]\in\mathcal J}
                                  \left(p(r)-\min_{[l,r]}p\right).
\end{equation}
\end{proposition}
\begin{proof}
First consider nonzero $Y,Z\in\mathcal O$ related by
\[
            Z=Y+f+\sum_j G_j,\qquad
               f\in R_B,\qquad G_j\in\mathcal O ,
\]
with $w_\infty(f),w_\infty(G_j)>w_\infty(Y)$. Omit zero
errors. We claim
\begin{equation}\label{eq:shorterr}
              w_2(Z)-w_2(Y)\le\lambda(Y)+\sum_j\lambda(G_j).
\end{equation}
Expand $f$ by Lemma~\ref{lem:unit}, collecting terms modulo
$K^\times$. Each nonzero term has $\lambda=0$ and has
real-place value strictly larger than $w_\infty(Y)$ by
Lemma~\ref{lem:monomials}. Call these terms and the nonzero
$G_j$ the error columns.

Take any basis $S$ of the span of the error columns from
these columns. Their span is contained in
$\{V:w_\infty(V)>w_\infty(Y)\}$, a $K$-subspace since the
valuation is trivial on $K^\times$. In particular $Y$ is
outside the span. Since $Z-Y$ belongs to it, $(Y,S)$ and
$(Z,S)$ are bases of the same space. Use $(Z,S)$ at two and
$(Y,S)$ elsewhere in \eqref{eq:integralbasis}. This gives
\[
       w_2(Z)-w_2(Y)\le \lambda(Y)+\sum_{V\in S}\lambda(V).
\]
It proves \eqref{eq:shorterr}. One can even minimize the
right side over independent sublists of error columns whose
span contains $Z-Y$, by the very same argument.

Take $Y=n_0$, $Z=x_J n_J$ and consistent representatives of
all cuts. Each piece $[l,r]$ contributes $x(l)s_{[l,r]}$
to $Z-Y$ by \eqref{eq:product}. Here $s_{[l,r]}$ denotes the
relative intercept. The selected pieces sum to an element
$f\in R_B$. Take the remaining contributions as $G_j$.
The ratio $x_{i+1}n_{i+1}/(x_i n_i)$ is one at an even
input and $1+1/(3n_i)$ at an odd input. Thus
\[
     \log\frac{x_j n_j}{x_i n_i}
       =\sum_{\substack{i\le t<j\\ n_t\ \mathrm{odd}}}
                    \log\left(1+\frac1{3n_t}\right).
\]
If $n_i$ and $n_j$ are odd, this is precisely the energy
$E_{u_j-u_i}(n_i)$ of the accelerated history in
\cite[\S1, (2)]{OH}. Here the formula also applies to pieces cut
at even states. Since the window has
$O_\U(H)$ steps at positive scaled height, each nonzero
contribution has strictly larger value at infinity than $Y$.

More precisely with $m=\min_{[l,r]}p$ the same products give
$w_\infty(s_{[l,r]})\ge m-p(l)$. Indeed their relative error
is at most $O_\U(H)\exp(-mH+o_\U(H))$. Only three occurs in
the denominator, with exponent at most the number of odd steps
of the piece. That number times $\log3/H$ has limit
$(r-l)\log2+p(r)-p(l)$ by the same ratio formula. Since
$x(l)$ is a unit,
\[
       \lambda(x(l)s_{[l,r]})\le(r-l)\log2+p(r)-m
\]
for each nonzero error. Finally $w_2(Z)=T_0\log2+w_2(n_J)$
and $w_2(Y)+\lambda(Y)\le p(0)$. Insert in
\eqref{eq:shorterr} and cancel the lengths of the intervening
pieces to obtain \eqref{eq:shortpack}.
\end{proof}

\subsection{Levels and times}
\begin{proof}[Proof of Theorem~\ref{th:shortcross}]
The crossing input is odd, with log height within $\log(3/2)$
of the threshold. Hence $p(q(h))=h$ and
\[
       (q(d)-q(c))\log2\ge (d-c)/(\gamma-1)
                  \qquad(h_0<c<d<\theta).
\]
In particular $q$ is strictly increasing. We can and do use
$I(h)$ as the representative of $q(h)$ for every level $h$.
On the entire time interval $[q(c),q(d)]$ the minimum of $p$ is $c$, by the
last-crossing condition.

\paragraph{The intervals that must be discarded.}
Use coordinates relative to $I(c)$. At $c<h<d$ put
$T_h=(q(h)-q(c))\log2$, $L_h=T_h+h-c$, and write
\[
          P=s_{cd}=P_h+Q_h,\qquad
          P_h=s_{ch},\quad Q_h=x_{ch}s_{hd}.
\]
The bit gain identity at positive scaled height in the proof
of Proposition~\ref{prop:shortpack} gives
\[
        (w_2,w_3,w_\infty)(x_{ch})=(T_h,-L_h,h-c).
\]
The denominator of $P_h$ divides the power of three contributed
by the prefix. The real value of $s_{hd}$ is nonnegative
in valuation, since the minimum on the intervening piece is
$h$. Consequently
\begin{equation}\label{eq:splitbounds}
 w_3(P_h)\ge-L_h,\qquad
 w_2(Q_h)\ge T_h,\qquad w_\infty(Q_h)\ge h-c .
\end{equation}
At primes other than two and three both pieces have nonnegative
valuation.

Suppose first $P=u+x_{cd}v$ for $u,v\in K$. Then
$(P_h-u)/x_{ch}$ belongs to $\OO$. Its value at three is
nonnegative by the prefix bound. Rewriting its numerator as
$x_{cd}v-Q_h$ gives nonnegative values at two and at infinity.
All other values are nonnegative as well, so this quotient
is in $K$. In global coordinates this means that on the
interval, including the two endpoints, one has
\begin{equation}\label{eq:common}
                 s(q(h))=C+x(q(h))k_h,\qquad k_h\in K
\end{equation}
with one common $C$. Indeed $C=s(q(c))+x(q(c))u$ works, with $k_c=-u$,
$k_d=v$. The constant is unique on any open
subinterval since two horizontal coordinates at distinct levels
have different two-adic values. Constants agree on overlaps,
so \eqref{eq:common} holds on each component of $U$.
For $i=I(h)$ and $j=I(h')$ in that component this gives
\[
 s_i-s_j=k_hx_i-k_{h'}x_j,\qquad
 x_i(n_i-k_h)=x_j(n_j-k_{h'})=n_0+C.
\]
The first identity is linear in the two pairs over $K$.
The second gives a linear relation between the states over
$B$, since the slopes are nonzero elements of $B$. In particular the whole component is in one
$B$-class in time coordinates.

Conversely, take the levels in one $B$-class outside $U$.
Write $s_h=s(q(h))$, $x_h=x(q(h))$ in global coordinates,
and expand $s_h$ minus a fixed reference intercept from the class
in the monomial basis of $R_B$. These differences are integral
because the denominators of the prefixes are powers of three.
Use one lift for each monomial class throughout. Write $a_h(V)$
for the coefficient of $V$, taking zero when absent. Set
$\rho(V)=-w_3(V)$ and let $X_h$ be the class of $x_h$.

If $u<v$ and $a_u(V)\ne a_v(V)$, the term occurs in
$s_v-s_u=x_u s_{uv}$. Here $w_2(s_{uv})\ge0$,
$w_3(s_{uv})\ge w_3(x_{uv})$ by the denominator bound, and
$w_\infty(s_{uv})\ge0$ because the minimum is $u$.
Consequently
\[
  w_3(V)\ge w_3(x_v),\quad w_2(V)\ge w_2(x_u),\quad
  w_\infty(V)\ge w_\infty(x_u).
\]
Other finite places give nonnegative values. These are
termwise inequalities by Lemma~\ref{lem:monomials}. The
product formula now gives
\begin{equation}\label{eq:termsupport}
  \rho(X_u)\le\rho(V)\le\rho(X_v),\qquad
  \rho(V)=\rho(X_u)\ \Longrightarrow\ V=X_u .
\end{equation}
Indeed equality on the left forces agreement at every place.
Each of the other prime valuations is nonnegative on every
term occurring in a difference, so if their sum is zero then
each vanishes. Also $\rho(X_v)-\rho(X_u)$ equals
$(q(v)-q(u))\log2+v-u>0$.

Fix two of our levels $c<d$ and let $S$ be the finite support
of $s_d-s_c$. Associate to each of our levels $h\in[c,d]$ the set
\[
       S_h=\{V\in S:\rho(V)\le \rho(X_h)\}.
\]
These sets are nested. We claim that among three of our levels
$u<h<v$ in $[c,d]$ we must have $S_u\ne S_v$. Otherwise
consider any term of $s_v-s_u$ apart from $X_u,X_v$.
Its weight is strictly above $\rho(X_u)$ and at most
$\rho(X_v)$. It cannot cancel against a term of $s_u-s_c$
by the upper bound in \eqref{eq:termsupport}. Nor can it
cancel against $s_d-s_v$, even in case of equality at the
right cut, by the equality rule in \eqref{eq:termsupport}.
It therefore lies in $S_v\setminus S_u$. With no such term
we would have $s_v-s_u\in x_u K+x_v K$, putting $h$ in $U$.

Thus at most $2(|S|+1)$ of these levels lie in $[c,d]$,
where $|S|$ denotes cardinality here. This includes ties and
the case of zero total intercept. Exhaust the class outside
$U$ by taking its endpoints towards its infimum and supremum,
including any attained extrema. The result is countable.
The assertion is immediate for a class with at most one level.

\paragraph{Counting the even steps.}
On any $[a,b]\subset(h_0,\theta)$ take
finitely many intervals $[c_i,d_i]$ with disjoint interiors,
each pair of endpoints mapping into the same $B$-class.
Apply \eqref{eq:shortpack} between $I(a)$ and $I(b)$ with the
selected time intervals $[q(c_i),q(d_i)]$ after translation.
Each intervening increase is just the difference of its
endpoint levels, even across a jump of $q$. Consequently
\begin{equation}\label{eq:shortmass}
 \frac{\gamma}{\gamma-1}\sum_i(d_i-c_i)
      \le\sum_i\big((q(d_i)-q(c_i))\log2+d_i-c_i\big)\le b .
\end{equation}

For intervals in $U\cap(a,b)$ the middle sum is exactly
\begin{equation}\label{eq:evencost}
     \frac{\gamma}{\gamma-1}\sum_i
                       \big(d_i-c_i+(\log2)e(c_i,d_i)\big).
\end{equation}
Indeed the number of odd inputs divided by $H$ tends to
$((q(d_i)-q(c_i))\log2+d_i-c_i)/\log3$.
To exhaust $U\cap(a,b)$, first fix any admissible family
in the definition of $\mathcal E(a,b)$. Cover arbitrarily
much of the rest by finitely many closed subintervals in
the gaps. The added even counts are nonnegative. Thus one
can approach the full open length while preserving any
chosen lower bound on the even count. Taking suprema and
then limits at $h_0,\theta$ gives \eqref{eq:gain}. For fixed $a$, the
nonnegative function $b\mapsto |G\cap(a,b)|-b/\gamma+a$
has derivative $\mathbf1_G(b)-1/\gamma$ almost everywhere.
At an interior zero where the derivative exists it must
vanish. Thus its zero set is null. The stated necessary
condition for equality follows from \eqref{eq:gain}.

On Borel level sets put $\nu(E)=|q(E)|$ and
$\mu(E)=|E|+\log2\,\nu(E)$. Indeed $q(E)$ is Borel since it
consists of times $t$ with $p(t)\in E$ and $q(p(t))=t$.
By injectivity $\nu$ is a finite nonatomic measure.
On this range $p$ is Lipschitz with constant $\log(3/2)$
by the crossing inequality. Hence
\[
           \frac{\gamma}{\gamma-1}|E|
                \le\mu(E)\le\gamma\log2\,\nu(E).
\]
The $\mu$-measure of any closed interval in $U\cap(a,b)$
is at most its summand in the middle of \eqref{eq:shortmass},
as the time range lies between its two endpoint dates.
Thus $\mu((a,b)\setminus G)\le b$ and
$\mu(G\cap(a,b))\ge(\log2)\nu((a,b))-a$.
The upper comparison gives \eqref{eq:crossrangemass}.
At each continuity level, sandwiching by crossings at two
nearby fixed levels shows that all dates allowed in the theorem
have the same normalized limit. They therefore differ by
$o_\U(H)$ steps and the changes of coordinates preceding the
theorem apply.

There is a useful refinement. Suppose $p$ has positive minimum
$h_0$ and $n_0+c$ is a positive odd integer unit of $\mathcal O$
for some $c\in R_B$ with $w_\infty(c)>w_\infty(n_0)$.
In \eqref{eq:shorterr} start with $Y=n_0+c$ and replace $f$
by $f-c$. More generally, for any such $c$ with $Y$ a
positive integer, the term $p(0)$ in \eqref{eq:shortpack}
can be replaced by
\[
    w_2(Y)+\lambda(Y)=p(0)-
                  \sum_{\ell\text{ odd prime}} w_\ell(Y).
\]
This discounts every fixed odd prime factor at its actual
normalized multiplicity. For an odd integer unit both
$w_2(Y)$ and $\lambda(Y)$ vanish, so the initial term can be
set to zero when starting at the original time zero.
Pack the selected intervals from zero to the crossing of $b<\theta$, then take limits.
The minimum on the first intervening piece is at least $h_0$,
and the other increases telescope as before. The right side of
\eqref{eq:shortmass} is now $b-h_0$. Keeping the even term gives
\begin{equation}\label{eq:shortodd}
            |G\cap(h_0,b)|\ge (b-h_0)/\gamma+(\log2)\mathcal E(h_0,b) .
\end{equation}
The upper comparison also gives
$|q(G\cap(h_0,b))|\ge |q((h_0,b))|/\gamma$.
This uses the same set $G$. Again the lower bound
$(b-h_0)/\gamma$ for level measure is strict for almost
every $b$, by the same derivative argument.

\paragraph{Independence and maximality.}
For a fixed countable list of parameters, include also $n_0$.
By the countability just proved and Lemma~\ref{lem:timeclass},
only countably many levels of $G$ give an intercept algebraic
over $\widehat B_H(\mathbf b,n_0)$. Thus for any finite atomless
Borel measure on $G$ almost every level gives a transcendental
intercept over that field.
Choose successively, adjoining
the previously chosen intercepts. Fubini's theorem gives
independence for almost every tuple. More explicitly, after fixing an independent prefix,
dependence of the next observation is algebraicity over the
field enlarged by that prefix. Its section is countable, hence
null for the next marginal. The exceptional sets
in time coordinates are countable unions of closed sets by the
diagonal argument in the lemma, and we pull them back by the
Borel map $q$.

By the proof of Lemma~\ref{lem:timeclass} the slope $x(t)$
is algebraic over $K$ with any fixed countable list adjoined
at only countably many times.
Since $q$ is injective, the same measurable induction gives
independence of the slopes almost everywhere. Put
$R=K(\mathbf b)$ and $S=\widehat B_H(\mathbf b,n_0)$.
The $x(t)$ lie in $S$. On the intersection of the two
full-measure sets we have independent $x_i$ over $R$ and
independent $s_i$ over $S$. This gives joint independence over
$R$ by first regarding a putative relation as a polynomial in
the $s_i$. Moreover, for \emph{all} $a_i\in R^\times$ and
$b_i\in R$ the same argument applies to
\[
       X_i=x_i a_i,\qquad Y_i=s_i+x_i b_i .
\]
The states $(Y_i+n_0)/X_i$ are independent over $S$ by an
invertible affine substitution in each $Y_i$. In particular
this proves the asserted conclusion for the smaller state
field $\widehat B_H(\mathbf b)$. All word changes allowed
above are included in these simultaneous substitutions.

An uncountable Borel subset of the line carries a diffuse
probability, for instance by a Borel isomorphism with
$[0,1]$ \cite{Kec}. On the given uncountable Borel subset of $G$ take
such a probability and restrict it to a compact subset of
positive measure. There $q$ is a homeomorphism onto its
image. On the support of the restricted measure every closed
exceptional set pulled back to a finite power has empty
interior, since it has product measure zero.

We adapt the construction in \cite[Theorem~1]{My}.
Enumerate the closed exceptional sets of all arities together.
Form a binary tree of nested compact sets of positive measure
with disjoint siblings and diameters tending to zero. At a
stage choose two points in each parent, in the support of
the measure restricted to that parent. Almost every such
choice gives distinct points and avoids the first finitely
many exceptional sets on every ordered tuple of distinct
chosen points, by absolute continuity of the restricted
products. Small disjoint closed balls about these points,
intersected with their parents, retain positive measure and
preserve all these avoidances by closedness. Increase the
number of conditions at each stage. Distinct infinite paths
separate at finite depth, so the limiting Cantor set has all
the required properties.

Finally any Borel set containing uncountably many points of
$U$ contains uncountably many in a single component, hence
supports there an atomless probability on dependent pairs.
For a subset meeting $U$ in positive measure, ordinary
Lebesgue measure suffices. This proves both maximality claims.
\end{proof}

\begin{corollary}[Independent times]\label{cor:shorttime}
With $H=J$ and $\epsilon>0$, suppose
\[
     H_0\le(1-\epsilon)J,\qquad H_J\ge(\gamma-1)\epsilon J .
\]
There is a Borel subset of $(0,1)$ of measure at least
$\epsilon/\gamma$ on which almost every finite tuple
in time coordinates (for Lebesgue measure) has both independence
properties with any fixed countable list adjoined. The Borel
set is independent of the list. For each such list one may
select a single Cantor set for all finite tuples of distinct times.
\end{corollary}
\begin{proof}
Discard all $B$-classes of positive time measure. They are
Borel by Lemma~\ref{lem:timeclass} and countable in number.
Every $B'$-class has null intersection with the remainder, so
the preceding Fubini and Cantor arguments apply with the
identity map, using the support of Lebesgue measure restricted
to a positive-measure compact subset of the remainder.

On any subwindow of normalized length $T$ with positive minimum
one can estimate the discarded measure by \eqref{eq:shortpack}.
Take finitely many discarded classes, approximate each from
inside by a compact set and use a finite mesh finer than the
separation of these disjoint compact sets. In each closed cell
join the extreme points of the set meeting it, if any. These
intervals have disjoint interiors and cover the compact sets.
Pass to the supremum over the compact approximations and
the finite lists. For selected intervals of total length
$L_0$ we have
\[
                L_0\log2\le p_{\rm start}+(T-L_0)\log(3/2).
\]
Consequently the remaining measure there is at least
$(T\log2-p_{\rm start})/\log3$. Globally discarded classes
of null intersection with this subwindow remove no additional
measure. Taking $T=1$ proves the result for positive minimum.
For minimum zero take the suffix from the last crossing of a
small positive log level $a$ to the endpoint. It has initial
rate $a$ and length at least $(p(1)-a)/\log(3/2)$. Letting
$a\downarrow0$ gives at least $p(1)/((\gamma-1)\log3)$,
which is at least $\epsilon/\gamma$ by the endpoint hypothesis.
\end{proof}

The positive slack matters for the Cantor conclusion.
For $n_0=2^J-1$ all $J$ inputs are odd, so
$n_i+1=2^{J-i}3^i$ and $s_i+x_i=1$. With $\epsilon=0$ the
endpoint conditions hold but even a single time fails both
independence tests.

\begin{proof}[Proof of Theorem~\ref{th:shortfinite}]
Take a counterexample sequence to one part with $N\to\infty$
and $\beta\to0$. Use scale $H=N$ and include the common
parameters as a fixed tuple in the ultrapower. For the general bound in part 1 a
failure requires $b/\gamma-a>\tau N$, while $b-a\le(\gamma-1)N$.
Thus $a<N$, $b<\gamma N$ and $H(n_0)\le a+N<2N$. Put
$\alpha=\lim_\U a/N$ and $\delta=\lim_\U b/N$. Apply
Theorem~\ref{th:shortcross} on
$(\alpha\log2,\delta\log2)$ and divide the levels by $\log2$
to use bit units. The rescaled surviving set has measure at least
$R=\delta/\gamma-\alpha$. At each of its points $h$ the function
$u\mapsto q(u\log2)$ is continuous. Thus if $m/N$ tends to $h$,
then $J_m/N$ tends to $q(h\log2)$ by sandwiching. The whole interval
$[m-\beta N,m+\beta N]$ stays inside $(a,b)$ along $\U$,
and both extreme dates have this same normalized limit.
For the refinement with odd $m_0$, including the indicated
sums of prime-power products,
the initial bound $H(n_0)=O(N)$ is given, the minimum is at
least $(\Lg m_0-1)N-O(1)$, and failure requires
$b-a>\gamma\tau N$. Use \eqref{eq:shortodd} with
$c=m_0^N-n_0\in R_B$ and $R=(\delta-\alpha)/\gamma$.
Indeed each summand of $c$ is a bounded product up to sign,
and the relative error gives the strict real-place inequality.
For part 2 simply use
Corollary~\ref{cor:shorttime}, with $R=\epsilon/\gamma$.
For the odd-power variant of part 2 take the same $c$ as
above. The minimum is positive on the normalized scale, and
the argument for \eqref{eq:shortodd} sets $p_{\rm start}=0$
in the proof of Corollary~\ref{cor:shorttime} on the full
window. This gives $R=1/\gamma$ regardless of the final
height.

In either case $R\ge\tau$. Almost every tuple in the $k$-th
power of the set has distinct normalized times and satisfies
both independence conclusions. Around each such tuple there
is a fixed open box in which all normalized grid tuples are
robust along $\U$. The grids are $m/N$ and $i/N$, respectively.
Otherwise take failing grid tuples converging to the prescribed
tuple by a diagonal choice. Even after the allowed moves the
indices differ from its representatives by $o_\U(N)$.
Both independence assertions therefore persist. But fixing
the test type, monomial pattern and a nonzero collected
coefficient position along $\U$ yields a nonzero relation.
The rational coefficients belong to $K$ and the prime products
to $\widehat B_H$, giving a contradiction.

Cover a compact subset of such tuples of measure greater than
$(R-\tau/2)^k$ by finitely many of these boxes with closures
inside the limiting open domain. For an interval of length $l$ the grid count is $Nl+O(1)$.
Taking products and inclusion--exclusion for the finite union
gives its volume after division by $N^k$ and passage to the
limit. The finite intersection of the corresponding sets in
$\U$ still belongs to $\U$. Along $\U$ these grid tuples are admissible
and robust, contradicting the proposed upper count with
normalized limit $(R-\tau)^k$.
\end{proof}

\section{Applications to integer trajectories}\label{sec:applications}

\subsection{A separated value at specified dates}
The length estimate has no hypothesis on the arithmetic form
of the start. With a special start there is also information
at dates specified in advance. In the next proposition $N$ is
the exponent in the starting value. The allowed dates can extend
beyond the first $N$ steps.

\begin{proposition}\label{prop:shortpower}
Fix $k,d,M,\mathcal P$, positive $\delta,\rho,\epsilon$ and
an odd integer $m>1$. There exist $\eta>0$ and $N_0$ such
that the following holds for every $N\ge N_0$. Suppose
\[
       |n_0-m^N|\le m^{(1-\rho)N},\qquad
          \delta N\le i_j\le(\Lg m-\delta)N\quad(1\le j\le k).
\]
Let $P\in\Q[\mathbf Y]$ be nonconstant of degree at most $d$.
Assume for distinct nonconstant monomials in its support that
\[
                  |(\alpha-\alpha')\cdot\mathbf i|\ge\delta N .
\]
If all coefficients of $P$ have height at most $\eta N$, then
\[
 \left|P(\mathbf n)-b\right|
 \ \ge\ e^{-\epsilon N}\max\left\{|b|,\
        \max_{\alpha\in\operatorname{supp}P}\mathbf n^\alpha\right\},
               \qquad \mathbf n=(n_{i_1},\ldots,n_{i_k}),
\]
for every integer $b$ satisfying a nonzero one-state test
\eqref{eq:test} without parameters, with bounds $d,M,\mathcal P$
and rational coefficient heights at most $\eta N$.
\end{proposition}
\begin{proof}
On a counterexample sequence with $\eta\to0$ take $H=N$.
The support can be fixed and $P$ now has coefficients in $K$.
All intervening states have log height bounded below by a
positive multiple of $N$ since a step loses at most one bit.
Write $U_j=m^N/x_{i_j}$. The ratio argument in
Proposition~\ref{prop:shortpack} gives
\[
      w_\infty(n_{i_j}-U_j)>w_\infty(U_j)=w_\infty(n_{i_j})<0 .
\]
Let $l$ be the smallest real-place value of the monomials.
It is negative. Put $T=P(\mathbf U)-P(\mathbf0)$. Each
nonconstant monomial changes by a term of value strictly
greater than its own when $\mathbf n$ is replaced by
$\mathbf U$. Thus $w_\infty(P(\mathbf n)-T)>l$.
The terms of $T$ have strictly negative and pairwise distinct
two-adic values by the separation assumption and oddness of
$m$. In particular they lie in distinct classes modulo
$K^\times$.

Write $M_0$ for the largest observed monomial in absolute
value, so $\log M_0/H\to_\U-l$. The failed estimate implies
$|b|\le 2(|P(\mathbf n)|+M_0)$ for large $N$ by absorbing
$e^{-\epsilon N}|b|$. Hence $b$ is of height $O_\U(N)$ and
$w_\infty(b-P(\mathbf n))>l$. Hence $w_\infty(b-T)>l$.
The test on $b$ places it in $B'$ by
Lemma~\ref{lem:unrestricted}. In a finite extension $E/B$
containing $b$ take the trace divided by $[E:B]$, obtaining
$b_0\in B$. Apply Lemma~\ref{lem:unit} to $b$ and
$b-T$. Integrality and the valuation bounds pass to normalized
traces, giving
$b_0\in R_B$, $w_2(b_0)\ge0$ and $w_\infty(b_0-T)>l$.

Write $b_0$ as a finite sum of bounded products with
coefficients in $K$, by the same lemma.
In this sum for $b_0$ collect products modulo $K^\times$.
Take a term of $T$ of real-place value $l$. It must occur
in $b_0$ with the same coefficient by the minimum rule at
infinity. Its negative two-adic value contradicts $w_2(b_0)\ge0$
by the minimum rule at two.
\end{proof}

In particular the case $k=1$ applies to the untruncated
state at every date in the indicated range, without a running
minimum condition. For larger $k$ the date separation is
needed only among the monomials being compared. This
conclusion concerns polynomials over small rationals. It gives
no joint independence over $\widehat B_H$ at arbitrary dates.

\subsection{Changing the scale from one observation to the next}
The next assertion needs no lower bound on the final state.

\begin{theorem}[Sampling on the scale of the observations]\label{th:shortcycles}
Fix $k,d,M,s,\mathcal P$ as in Section~\ref{sec:first}.
Suppose $N\to\infty$ through windows of distinct inputs with
$H_0=o(N)$. In each window choose any set $D$ of input dates
satisfying
\[
    R=\{0\le i<N:n_i,n_{i+1}\text{ both odd}\}
               \ \subseteq\ D\ \subseteq\ \{0,\ldots,N-1\}.
\]
Use the two tests of Section~\ref{sec:first}, with coefficient
height at most $\beta\min_j H_{i_j}$ and independent moves of
each $i_j$ by at most $\beta H_{i_j}$ steps. The original
dates belong to $D$. Moved dates may leave $D$ but must
remain in $[0,N)$.
For any nonnegative $\beta$ tending to zero, the lower limit
of the fraction of robust tuples in $D^k$ is at least
$\gamma^{-k}$, uniformly in the common parameters.

In particular we may sample all inputs, just the odd inputs,
or only $R$. The result applies to any sequence of primitive
positive cycles of increasing length read from a minimum.
\end{theorem}
\begin{proof}
Put $a_i=(\gamma-1)\mathbf 1_R(i)$, $\sigma_i=1+a_i$.
We first bound the weight of positions detected by a test
in just one observation. A slightly enlarged test makes
this reduction work even when the other observations move
on different scales.

Record a position by $(n,x,s)$, its state and its inverse
prefix. A change of cost at most $l$ takes the form
\[
             (n,x,s)\longmapsto
             ((n+v)/u,xu,s+xv),\qquad
   u\in\Q^\times,\quad v\in\Q,\quad
   \max(\htp(u),\htp(v))\le l .
\]
In this auxiliary test both the original and the transformed
triples belong to $\Z_{\ge0}\times\Q^2$. Moving $j$ steps in
either direction costs $O(j)$ by \eqref{eq:product}. Fix a
sufficiently large absolute constant $A$ and put
$l_i=A(1+\beta H_i)$. Fix a common list of bounded size for
the entire window. In the enlarged test all parameter factors
in \eqref{eq:test} must come from this list, with repetitions
allowed and the same total degree bound $d$. In either type
of $k$-position test, with coefficient heights at most $l_i$,
leave one observation free. Fill each other scalar coordinate
with a member of the list or a coordinate obtained by a change
of cost at most $l_i$ from a triple of members of the list.
Require the resulting
polynomial in the free observation to be nonzero.
Put $i\in B_1$ if such a polynomial vanishes after a change
of cost at most $l_i$ at $i$. This definition is monotone
under enlargement of the list. We claim, uniformly for
every fixed bound on its size, that
\begin{equation}\label{eq:shortweight}
             \sum_{i\in B_1}\sigma_i
                       \le H_0+\sum_{i<N}a_i+o(N).
\end{equation}

\paragraph{One block.}
Fix $C>1$ and $\xi>0$. In a block with starting height $h$,
length $J\le Ch$ and all heights including the output in
$[h/C,Ch]$, we claim
\[
            \sum_{B_1\text{ in block}}\sigma_i
                          \le h+\sum_{\rm block}a_i+\xi h
\]
for all sufficiently large $h$ and sufficiently small $\beta$.
On a counterexample sequence with $h\to\infty$ and $\beta\to0$
use scale $H=h$ and local normalized time $t$. Let $\nu$ be
the limiting measure of the masses $a_i/h$ at these times.
Indeed the ultralimit of the cumulative sums is Lipschitz,
so $0\le\nu\le(\gamma-1)\,dt$. On $[l,r]$ one has
\[
       p(r)-\min_{[l,r]}p\le \log2\,\nu([l,r]).
\]
Pair each odd input followed by an even one with its successor.
Their combined effect is $(3n+1)/4\le n$. From a minimum to
the right end only marked steps and possibly the last step
can contribute to a gain.

Write $E$ for the union of the $B$-classes of positive time
measure in this block. Using the last display in
\eqref{eq:shortpack} and approximating by compact sets for
$dt+\nu$ as before yields
\[
                 |E|+\nu(E)\le 1+\nu([0,T_0]).
\]
The set of ultralimits of normalized positions from $B_1$
in this block is compact by diagonal selection. More precisely,
for each point of a convergent sequence take approximating
positions within $1/l$ for its $l$-th member along $\U$,
then choose the largest available $l\le j$ in column $j$.
Except for a null set these limits lie in $E$, by
Lemma~\ref{lem:timeclass} and the singleton argument for
Theorem~\ref{th:shortcross}. To see this, adjoin the common
list, the state at the block start and both preceding prefix
coordinates. In this block $l_i=o_\U(h)$, so every rational
used in a change belongs to $K$. The fixed coordinates of
the test belong to the enlarged coefficient field, and the
free observation is obtained from the local one by invertible
affine transformations over that field. One collected
coefficient stays nonzero along $\U$, by the finite degree
and number of slots. Thus a failure gives a genuine relation
over the appropriate enlarged field. The bad times lie in
countably many classes, of which the null ones cost nothing.
Every finite open interval cover
of the compact set covers the normalized bad positions along
$\U$, since otherwise a missed position has a limit outside
the cover. By regularity and absence of atoms their limiting
weight divided by $h$ is at most $|E|+\nu(E)$. This contradicts
the fixed slack. If $T_0=0$ the claim is immediate.

\paragraph{Subdivision.}
Use the clock $t_i=\sum_{j<i}1/H_j$. Starting at zero,
take consecutive strips $[b,j)$, each stopping at the first
$j$ with $t_j-t_b\ge L_0$, until the remaining length is
less than $L_0$. Here $L_0>2$ is fixed. In each full strip
cut at a position of least height. The cut costs at most
$(j-b)/L_0$ since $\sum_{b\le i<j}1/H_i\ge L_0$.
The interior cuts thus cost at most $N/L_0$ in total.
Include $0,N$ as boundaries. Each block between cuts has
clock length at most $L=2(L_0+1)$. Since
$|\log H_{i+1}-\log H_i|\le2/H_i$, all its heights are
within a factor $\exp(2L)$ of the starting height $h$,
and it has at most $L\exp(2L)h$ steps. Use this last
multiplier for $C$. Blocks starting below the threshold have
bounded heights throughout, so together they contribute only
$O_{L_0,\xi}(1)$ positions by distinctness. Sum the block
bounds and let first $N$ and then $L_0$ tend to infinity
with $\xi$ fixed. Since $H_0=o(N)$ this proves
\eqref{eq:shortweight}.

\paragraph{Tuples.}
Fix $\eta>0$. If some list of at most $s+d+1+3k$ parameters
detects more than $\eta N$ remaining positions in the sense
of $B_1$, discard all it detects. Repeat until no such list
exists. There are at most $\lceil1/\eta\rceil$ rounds.
Concatenate the lists and use \eqref{eq:shortweight} once.
This bounds the entire discarded weight by
$(\gamma-1)|R|+o(N)$. Write $S$ for the remaining set.
It is common to all parameters and all admissible samples $D$.
For any allowed $D$ the weight of $D$
before deletion is $|D|+(\gamma-1)|R|$. The remaining
weight in $D$ is at least $|D|-o(N)$, so
$|D\cap S|\ge |D|/\gamma-o(N)$.

For a given common list suppose a test vanishes after
allowed moves from a tuple in $S^k$. After specialization
at the list it takes a nonzero value somewhere on the grid
$\{0,\ldots,d\}$ in each scalar coordinate, by the univariate
root bound applied successively. Starting there, substitute
the moved observations one at a time in order of increasing
original height, breaking ties by position. For pairs replace
both coordinates together. At the first zero the polynomial
in the current observation was nonzero just before substitution.
If its original position was $i$, all earlier changes cost at
most $l_i$ and the coefficient budget is at most $l_i$.
Hence $i$ is detected by the original list augmented with
$0,\ldots,d$ and the three original coordinates at every
\emph{other} position.

Fix the slot of this first zero and all other positions.
The enlarged list is fixed, even though the order and the
moves may vary. By construction there are at most $\eta N$
choices for the remaining position. This excludes at most
$k\eta N^k$ tuples. We also exclude tuples with two positions
within $2\beta\max_i H_i$ of one another, at a cost of
$O_k((1+\beta\max_i H_i)N^{k-1})=o(N^k)$ since
$\max_i H_i=O(N)$. The remaining positions stay distinct
under all allowed moves.

If $Q$ counts odd inputs, distinctness gives
$H_N=H_0+\gamma Q-N+O(\log(2N))$ by summing the $O(1/n_i)$
errors at even steps. Thus $|R|\ge2Q-N-1\ge(2/\gamma-1)N-o(N)$.
Now let $\eta\downarrow0$ to obtain the fraction claimed.

Finally on primitive cycles the minimum has $H_0=o(N)$.
Otherwise along a subsequence with $H_0\ge cN$, $c>0$,
the step ratios give $2^N/3^Q=1+O(N2^{-cN})$. This contradicts
Lemma~\ref{lem:monomials} at scale $N$ applied to $1,2^N/3^Q$,
whose two-adic values differ.
\end{proof}

For instance, fix $d,M,s,\mathcal P$ and $\epsilon>0$. On
every sufficiently long primitive positive cycle, no list of
$s$ common parameters describes a fraction $1-1/\gamma+\epsilon$
or more of the odd states by single-state tests with
$c_\nu=\pm1$. If there are infinitely many such cycles their
periods are unbounded. Indeed, each word of length $N$ with
$Q$ odd inputs gives an affine map of slope $3^Q/2^N\ne1$,
hence at most one fixed point. Conversely, finitely many cycles
can be covered by linear equations by including all their states
among the parameters. This criterion leaves finiteness open.

\begin{corollary}[All last crossing dates]\label{cor:shortrecords}
In an arbitrary window let $D=\{i<N:H_i<\min_{i<j\le N}H_j\}$.
With the allowances of Theorem~\ref{th:shortcycles}, for fixed
test data and any $\tau>0$, some $\beta>0$ works in all
sufficiently long windows so that the number of robust ordered
tuples in $D^k$ is at least
\[
        \gamma^{-k}\big(|D|-\min_{0\le i\le N}H_i-\tau N\big)_+^k .
\]
The original set $D$ consists precisely of the dates which
occur as last crossings of some real bit level below $H_N$,
before any moves. No distinctness of the entire window is
assumed. One may enlarge $D$ by input dates $0\le i<N$ with
$H_i-\min_{i\le j\le N}H_j\le\beta H_i$, provided the states
on the enlarged set are distinct, and use its new size in
the bound.
\end{corollary}
\begin{proof}
Put $m_i=\min_{i\le j\le N}H_j$. The levels selecting $i$
form $[H_i,m_{i+1})$ for the original dates in $D$.
Allow the enlargement from now on. On $D$ use weights
$b_i=1+m_{i+1}-m_i\le\gamma$. They sum to $|D|+H_N-m_0$
since $m$ increases only on $D$. We claim that in the
one-position estimate the failing weight on $D$ is at most
$H_N+o(N)$ as both the test allowance and the relative
tolerance defining the enlargement tend to zero. They can
tend to zero at different rates.

It suffices to consider $D\ne\varnothing$ and $m_0\le N$.
Start at $\min D$, of height at most $m_0/(1-\beta)$,
since no strict increase of the suffix minimum has been
skipped. In a block of the preceding
proof with initial and final heights $h,h'$ and block minimum
$m$, replace the block estimate there by
$h+h'-m+\xi h$. Indeed let $\nu$ be the limiting measure of
$b_i/h$ on $D$ in the block. At two limits $l<r$ of such dates,
\[
             \nu([l,r])\le r-l+(p(r)-p(l))/\log2
\]
by telescoping, since $H_i-m_i\le\beta H_i=o(h)$ on $D$
in the block as $\beta\to0$.
The measure has no atoms since the weights are bounded.
Inside the compact set of limits of failing dates the endpoints
of selected intervals have limiting heights no greater
than any subsequent height by the same estimate.
More explicitly, the compact set of limits of failures lies,
up to a Lebesgue null set, in the union of the positive-measure
classes, as in the one-block argument. Since $\nu\le\gamma\,dt$,
approximate its intersections with finitely many such classes
from inside by compact sets for $\nu$. Join extreme points in
each sufficiently fine mesh cell, so both endpoints are limits
of failures in one class. After the first selected interval
every intervening minimum is therefore the left height. The first intervening minimum is
at least the block minimum. Apply \eqref{eq:shortpack}, adding
the selected height increases to both sides. The preceding
compact approximation bounds the limiting failing weight by
$(p(0)+p(T_0)-\min p)/\log2$, as claimed.

In the sum the very first $h-m$ is at most
$\beta m_0/(1-\beta)=o(N)$.
Each interior cut costs at most twice its height, and the
bounded-height blocks contain just $O(1)$ members of $D$,
since these states are distinct. The same strip subdivision,
letting $L_0$ grow and $\xi$ decrease, now proves
the claim. Repeat the concatenation and substitution
argument on $D$, using the original word maps for moves
anywhere inside the window. The remaining positions have
weight at least $|D|-m_0-o(N)$, each of weight at most $\gamma$.
Letting $\eta$ decrease gives the result, by contradiction
along any failing sequence with $\beta\to0$.
\end{proof}

\paragraph{A fixed starting value.}
There is a distinction between finding a level and passing a
test there. For a fixed positive integer $n_0$ let $c_N$ indicate that the
\emph{open} interval $(\min_{0\le i\le N}H_i,H_N)$ contains
an integer. Then the orbit reaches $1$ if and only if
\[
         \liminf_{L\to\infty}\frac1L\sum_{N=1}^L c_N
                      \le \frac17 .
\]
Indeed after reaching $1$ the indicator vanishes. Otherwise
each odd input is at least $3$. With $Q$ odd inputs before
$L$ we have $2^L\le 2^L n_L\le n_0(10/3)^Q$.
Among these $L$ inputs at least $2Q-L-1$ adjacent pairs are
both odd, since the even inputs separate at most $L-Q+1$
runs. Each pair gains $2(\gamma-1)>1$ bits and gives a
different endpoint with indicator one. The lower frequency
is thus at least $2/\Lg(10/3)-1>1/7$, using $(10/3)^4<2^7$.
This criterion says nothing about the complexity of an equation
at the selected date.

\subsection{Simultaneous bounds for three clocks}
Write $Q$ for the number of odd inputs, $g=\gamma-1$.
For the ordinary map $n\mapsto 3n+1$ on odd inputs and
$n\mapsto n/2$ on even inputs, insert $3n_i+1$ just after
each odd $n_i$. This gives $N+Q$ inputs. At an inserted input
use the inverse prefix $(x_i/3,s_i+x_i/3)$.
Apply the tests and height allowances of
Theorem~\ref{th:shortcycles} in this longer window, with
moves counted in ordinary steps. For odd sampling we continue
to count moves in shortcut steps.

\begin{corollary}\label{cor:clocks}
Under the hypotheses of Theorem~\ref{th:shortcycles}, fix
the test data and write $f_{\rm all}, f_{\rm odd}, f_{\rm ord}$
for the infima over common parameters of the robust fractions
on the shortcut, odd and ordinary inputs, respectively. Then
\begin{align}
 N f_{\rm all}^{1/k}+g Q f_{\rm odd}^{1/k}&\ge N-o(N),
                                                     \label{eq:trade}\\
 \max(f_{\rm all},f_{\rm odd})^{1/k}
                  &\ge \frac{N}{N+gQ}-o(1),\notag\\
 f_{\rm ord}^{1/k}&\ge 1-\frac{2gQ}{\gamma(N+Q)}-o(1).
                                                     \label{eq:ord}
\end{align}
If $H_N=o(N)$, the last two lower bounds tend to
$\gamma/(2\gamma-1)=0.73042\ldots$ and
$1-2g/(\gamma(\gamma+1))=0.71444\ldots$, respectively.
\end{corollary}
\begin{proof}
Use the same remaining set $S$ in all counts. We may take
$\eta\to0$ sufficiently slowly in its construction, since the
weight bound holds for each fixed $\eta$ and the number of
excluded tuples divided by $N^k$ is $O_k(\eta)+o(1)$.
Write $b,a,r$ for the total, odd and $R$ counts
discarded. Since $a-r\le Q-|R|$,
\[
           b+gr\le g|R|+o(N),\qquad b+ga\le gQ+o(N).
\]
Thus $f_{\rm all}^{1/k}\ge1-b/N-o(1)$ and
$f_{\rm odd}^{1/k}\ge1-a/Q-o(1)$ give \eqref{eq:trade}
and the maximum bound.

Keep the inserted inputs attached to $S$ as well.
Inserted heights differ by $O(1)$ from those of the projected
inputs. Moving from an attachment to a requested observation
uses an invertible word map of length $O(1+\beta H_i)$ from
the projected position. Choose $A$ large enough from the
start to cover both its cost and the required coefficient
height. Order by projected height in the grid substitution.
Each projected position has at most two lifts. Thus after
fixing the other slots there are at most $2\eta N$ choices
for the slot where a test first vanishes. Tuples with repeated
projections cost $O_k(N^{k-1})$, and pairs within twice the
maximum move in ordinary time again cost $o(N^k)$ tuples.
Now $a\le b$ and $g<1$ give
\[
                 \gamma(b+a)\le2(b+ga)\le 2gQ+o(N).
\]
This proves \eqref{eq:ord}. The final assertion follows
from $Q/N\to1/\gamma$ by the height identity above.
\end{proof}

\section{Optimal counts and improved proportions}\label{sec:examples}

\subsection{Recovering the measure from finite counts}
Consider a sequence of windows as in Theorem~\ref{th:shortfinite}(1),
with $H_0=O(N)$ and $N\to\infty$. Use scale $H=N$. Write
\[
 \alpha=\lim_\U a/N,\quad \delta=\lim_\U b/N,\quad
 A=(\alpha\log2,\delta\log2),\quad
 w=\frac{|A|}{\log2},\quad g=\frac{|A\cap G|}{\log2}.
\]
Assume $\alpha<\delta$. Here $w$ and $g$ measure widths in
bits per step. The number of integer levels divided by $N$
tends to $w$ along $\U$.

Fix $d,M,\mathcal P$. We use three conventions for counting
ordered $k$-tuples of integer levels in $(a,b)$.
\begin{enumerate}
\item Use both tests with the margins, bracketing and moves
of Theorem~\ref{th:shortfinite}(1), requiring distinct dates
throughout.
\item Keep all these requirements but use only the state tests.
\item Use only state tests at the exact crossings, with no
margins or moves. Require distinct levels and dates.
\end{enumerate}
In each case the coefficient height bound is $\beta N$.
For any one convention let $C_{N,k}(\mathbf b,\beta)$ be the
count for the given window. Define
\[
 F_{k,s}(\beta)=\lim_\U\frac{1}{N^k}
       \min_{\mathbf b\in\C^s}C_{N,k}(\mathbf b,\beta),
 \qquad L_{k,s}=\lim_{\beta\downarrow0}F_{k,s}(\beta).
\]
The minimum is attained since the counts are integers in a
finite range. The right limit exists by monotonicity. It may
be taken separately for each $k\ge1$ and $s\ge0$.

\begin{theorem}[Two ways to recover the surviving measure]\label{th:exact}
Suppose $2,3\in\mathcal P$, $d\ge1$ and $M\ge3$. Each of
the three conventions satisfies the following assertions.
\begin{enumerate}
\item \emph{Increasing the number of parameters.}
Let $E$ be the union of at most $s$ components of $A\cap U$.
Then
\begin{equation}\label{eq:componentbound}
        g^k\le L_{k,s}\le \left(w-\frac{|E|}{\log2}\right)^k .
\end{equation}
Consequently
\begin{equation}\label{eq:minimax}
                    \lim_{s\to\infty} L_{k,s}=g^k .
\end{equation}
If $A\cap U$ has only $r$ components, $L_{k,s}=g^k$
already for $s\ge r$.

\item \emph{Increasing the tuple length.}
If $M\ge4$, for any sequence of nonnegative integers $s_k$,
\begin{equation}\label{eq:arity}
                \lim_{k\to\infty} L_{k,s_k}^{1/k}=g .
\end{equation}
In particular one may take $s_k=0$ throughout.

\item \emph{Order of limits.}
At any fixed tolerance $\beta>0$,
\[
 \begin{aligned}
 s\beta\ge\log4 &\quad\Longrightarrow\quad F_{k,s}(\beta)=0,\\
 (k-1)\beta\ge\log3 &\quad\Longrightarrow\quad F_{k,s}(\beta)=0 .
 \end{aligned}
\]
The first condition already forces the finite minimum to
vanish in each window. The second forces the count to vanish
for \emph{every} parameter vector in each window, even for an
empty prime list. Thus either growth limit taken at fixed
positive tolerance gives zero.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{The lower bound.}
Fix $k$ and $s$. If $L_{k,s}<g^k$, take a number strictly
between them. For each integer $l\ge1$ the normalized minimum
at $\beta=1/l$ lies below this number along $\U$. Choose the
largest such $l\le N$ at each index, ignoring indices with
no choice. This gives $\beta_N\to_\U0$ and minimizing lists
representing $s$ common parameters in the original ultrapower.
The compact box argument in the proof of
Theorem~\ref{th:shortfinite}, applied to $(A\cap G)^k$
in bit units, contradicts the choice even for the first
convention.

\emph{One parameter per component.}
A component of $A\cap U$ has a common $C$ in
\eqref{eq:common}. Choose a rational representative sequence
for $z=n_0+C$. At a continuity level $h$ of $q$ in that
component, any sequence of grid levels $m$ with
$m/N\to_\U h/\log2$ gives, for $i=J_m$,
\begin{equation}\label{eq:blocking}
          n_i=U_i z+c_i,\qquad U_i=3^{u_i}/2^i,\qquad c_i\in K .
\end{equation}
Indeed $i-I(h)=o_\U(N)$ and \eqref{eq:product} preserves the
same $C$ under this change. At each finite index use the exact
rational difference $c_i=n_i-U_i z$. For any fixed $\beta>0$
its height is at most $\beta N$ along $\U$. The corresponding
three-term test is nonzero after specialization since the
coefficient of the state is one. Here and below we omit
terms with zero rational coefficient.

For this same representative of $z$, the height bound holds
on a whole neighborhood of $h$ along $\U$. Otherwise a diagonal
choice of failing grid points would contradict
\eqref{eq:blocking}. Call the covered grid points blocked by
$z$. Take one such parameter for each component in $E$,
padding the list if needed. The discontinuities of $q$ are
countable. By covering compact subsets of the remaining levels
in $E$ by finitely many of the neighborhoods, we block at
least $|E|/\log2$ levels per step in the ultralimit.
Any tuple using one of them fails even the third convention.
This proves \eqref{eq:componentbound}. Finite unions exhaust
the length of $A\cap U$, and $|A\cap U|/\log2=w-g$.
This proves the first part.

\emph{Eliminating the parameter.}
Suppose $M\ge4$. If two coordinates with dates $i,j$ are
blocked by the same $z$, relabel these slots as $1,2$.
Their states satisfy
\begin{equation}\label{eq:collision}
               U_j(Y_1-c_i)-U_i(Y_2-c_j)=0 .
\end{equation}
This is a nonzero test of degree one with at most four terms
and no parameters. The two constant terms count separately.
Their sum need not admit a single allowed prime-power factor
times a rational of the required height. Hence a passing tuple
has at most one coordinate blocked by each $z$.

Fix $\eta>0$. Select $r$ components covering all but at most
$\eta\log2$ of the length of $A\cap U$. As above, mark the
levels blocked by their $r$ witnesses. These witnesses need
not belong to the list of $s_k$ test parameters. At each fixed
$\beta>0$ the unmarked levels have upper limiting count per
step at most $g+\eta$ along $\U$. Assign weight $0<\lambda<1$
to each marked level and weight one to every other level.
Each passing tuple has product weight at least $\lambda^r$.
Summing product weights over all ordered tuples, including
repetitions, gives the $k$-th power of the total weight. Hence
\[
       \lambda^r F_{k,s_k}(\beta)
             \le (g+\eta+\lambda w)^k .
\]
The same bound holds for $L_{k,s_k}$. The number $r$ is fixed
before $k$ varies. Take $k$-th roots, let $k$ grow, and then
let $\eta$ and $\lambda$ tend to zero. Together with the
lower bound this proves \eqref{eq:arity}, including $g=0$.

\emph{Positive tolerance.}
Let $L,t$ be nonnegative integers with $L\log4\le\beta N$ and
$N\le t(2L+1)$. Cover the input dates by $t$ consecutive blocks
of $2L+1$ dates starting at zero, continuing the orbit beyond
the window if necessary to define the centers. For a block
centered at $j$ take $z=x_jn_j$. The difference $c_i=n_i-U_i z$
is zero at $j$. Moving one step in either direction sends the
difference $y$ to one of
\[
                  y/2,\quad (3y+1)/2,\quad 2y,\quad (2y-1)/3 .
\]
Each increases logarithmic height by at most $\log4$.
Thus this one $z$ blocks every date in the block.

If $s\beta\ge\log4$, take $t=s$ and
$L=\lfloor\beta N/\log4\rfloor$. Then $2L+1\ge\beta N/\log4$,
so the centers supply a parameter list excluding every level.

For the bound in $k$ we use just three terms. Consider a
passing tuple with $k\ge2$. Among its distinct exact crossing
dates in $[0,N)$ choose a closest pair $i<j$. Then
$\Delta=j-i\le(N-1)/(k-1)$. If the intervening word has $u$
odd inputs, the corresponding two states satisfy
\begin{equation}\label{eq:closepair}
             2^\Delta Y_2-3^uY_1-D=0,\qquad
                       0\le D\le3^\Delta-2^\Delta .
\end{equation}
Indeed $D$ starts at zero. Appending an even input to a word
of length $l$ leaves $D$ unchanged, and appending an odd input
replaces it by $3D+2^l$. Induction gives the bound. Omit the
constant term if $D=0$. Every rational coefficient has height
at most $\Delta\log3$, which is at most $\beta N$ when
$(k-1)\beta\ge\log3$. This test uses neither parameters nor
prime-power multipliers. Since the exact dates are among the
allowed choices in all three conventions, we have a contradiction.
\end{proof}

The order matters whenever $g>0$. The close-pair test
\eqref{eq:closepair} costs up to $\Delta\log3$ in coefficient
height. At fixed $k$ this can be linear in $N$, whereas
\eqref{eq:arity} sends $\beta$ to zero first. Each $s_k$ is
also fixed before the window length tends to infinity. The
formula gives no uniformity for lists growing with $N$.

\subsection{Testing a parity word}
For a contiguous subword $W$ of the $N$ steps, call its
affine map small at tolerance $\kappa$ if
\begin{equation}\label{eq:finiteword}
      r'= (r+s_W)/x_W,\qquad r,r'\in\Q,\qquad
                        \max(\htp(r),\htp(r'))\le\kappa |W|
\end{equation}
is solvable. For a specified integer height cap this is a finite test.
Put $B=\lfloor\exp(\kappa |W|)\rfloor$. Enumerate $u/v$ with
$|u|\le B$, $1\le v\le B$ and $\gcd(|u|,v)=1$. Reduce the
output and check the same bounds on its numerator and
denominator. The integer cap must be supplied exactly for a
decision at its boundary.

\begin{corollary}\label{cor:speed}
Fix $C,\kappa>0$ and $0\le\xi\le 1-1/\gamma$.
In Theorem~\ref{th:shortfinite}(1) suppose $H(n_0)\le CN$.
For every $\tau>0$ there are $\eta,\beta>0$ and $N_0$
such that one can replace $b/\gamma-a$ by
\[
                      b/(\gamma(1-\xi))-a
\]
provided every subword small at tolerance $\kappa$ has at
least $\xi |W|-\eta N$ even steps. For the odd-power
refinement one can likewise use $(b-a)/(\gamma(1-\xi))$.
At the endpoint $\xi=1-1/\gamma$ the bound in either case
is $(b-a-\tau N)_+^k$.
\end{corollary}
\begin{proof}
On a violating sequence take $\eta,\beta\to0$, $N\to\infty$.
Every closed interval $[c,d]$ inside $U$ gives
\eqref{eq:finiteword} with heights $o_\U(N)$ by
\eqref{eq:common}. Since the limiting length divided by
$N$ is at least $(d-c)/\log(3/2)>0$, the tolerance
$\kappa|W|$ applies along $\U$. The height identity yields
\[
      d-c\le(\gamma(1-\xi)-1)(q(d)-q(c))\log2 .
\]
If the multiplier is zero there are no such intervals.
Otherwise the middle sum in \eqref{eq:shortmass} is at least
$\gamma(1-\xi)/(\gamma(1-\xi)-1)$ times the sum of the
selected level lengths inside $U$. Use the same upper bound
as before, or $b-h_0$ in the normalized odd-power argument.
Exhaust the open set and apply the proof of
Theorem~\ref{th:shortfinite} with the new limiting measure.
\end{proof}

For example, if every run of odd inputs has length at most
$m$ and $m\ge2$, take $\xi=1/(m+1)$, since the end loss is
at most one. For $m=2$ the coefficient of $b$ is
$3/(2\gamma)=0.94639\ldots$. Every all-odd word fixes $-1$,
so restricting this run bound to words satisfying
\eqref{eq:finiteword} would give the same hypothesis.
If no subword of length at least $\epsilon N$ satisfies
\eqref{eq:finiteword}, where $\epsilon\le\eta$, the full
endpoint estimate applies.

\subsection{Examples with contrasting counts}
All binary words of length $N$ occur as shortcut parities
of exactly one starting class modulo $2^N$. Indeed two inputs
of the same parity have their difference multiplied by $1/2$
or $3/2$. Induction gives coincidence of the first $j$ parities
exactly when the difference is divisible by $2^j$, and counting
classes gives surjectivity. In the examples choose the unique
representative in $[2^N,2^{N+1})$.

\begin{proposition}[Bernoulli words]\label{prop:random}
Let the bits be independent, each having probability $p$
of being odd, $1/\gamma<p<1$. With probability one, on the
first $N$ bits the rise in bit length from the minimum to
the endpoint is $(\gamma p-1)N+o(N)$. In this band the
robust fraction of ordered integer level tuples tends to one
for any fixed test data and any nonnegative $\beta_N\to0$,
uniformly in the common parameters, even with the bracketing
requirement.
\end{proposition}
\begin{proof}
The strong law gives $u_i/i\to p$. The elementary inequalities
\eqref{eq:intprofile} below give
$0\le H(n_i)-(N+\gamma u_i-i)\le2$ uniformly up to $N$.
Since $\gamma p>1$, the minimum is $N+O(1)$ for almost
every bit sequence and the endpoint has the stated rise.

Choose $0<\kappa<\min(\log2,-\log p)/4$. For a fixed $r$
all words of length $L$ satisfying \eqref{eq:finiteword}
with this input have the same first $\lfloor L/2\rfloor$
bits. Indeed let $x,y$ realize two such words with odd counts
$u,v$ and rational outputs $s,t$, respectively. The identity
$2^L(T^L(x)-s)=3^u(x-r)$ and its analogue for $y$ give
\[
          2^L\mid\operatorname{den}(s)
                      \operatorname{den}(t)(x-y),
\]
by eliminating $r$ and using the oddness of $3$. The product
of denominators is at most $\exp(2\kappa L)<2^{L/2}$.
The parity congruence proves the claim.

There are at most $3\exp(2\kappa L)$ choices of $r$.
A prescribed prefix has probability at most
$p^{\lfloor L/2\rfloor}$ since $p>1/2$. The product of these
bounds decays exponentially. For each integer $c\ge1$, sum
over $L$ and the first $cL$ possible starting positions.
Borel--Cantelli excludes such words there for all sufficiently
large $L$, simultaneously for all $c$. This excludes every
length at least $\epsilon N$ in the first $N$ bits eventually
for each $\epsilon>0$. Apply Corollary~\ref{cor:speed} at
the endpoint, first for fixed $\tau$ and then as $\tau\downarrow0$.
\end{proof}

\subsection{Prescribing the exceptional intervals}
Even the entire limiting height function need not give any
information on which levels survive.

\begin{theorem}[Prescribing the surviving levels]\label{th:prescribe}
Fix positive integers $l,m$ with $1/\gamma<m/l<1$. Put
$v=\gamma m/l-1$. Given any relatively closed $F\subset(0,1)$,
there are windows with $N\to\infty$, $l\mid N$, such that
every aligned block of $l$ bits has exactly $m$ odd inputs,
\[
       H(n_i)=N+vi+O_l(1)\quad(0\le i\le N),\qquad
       G=\{(1+vt)\log2:t\in F\}
\]
at scale $H=N$ for every nonprincipal ultrafilter. In particular
any chosen fraction of the open band can survive, with the
same slope and even the same counts in each aligned block.
\end{theorem}
We first give the construction, then prove its finite
arithmetic property in Lemma~\ref{lem:det} and return to the
crossing statement.

\paragraph{Three blocks and a deterministic rule.}
Take $N=l4^n$. We have $2\le m<l$ since $\gamma<2$.
Number positions from zero. For $j=0,1,2$ take the block with
ones in the first $m+1$ positions except at $j$, and zeros
thereafter. Denote these blocks by $V,W_0,W_1$ respectively.
Write $A=3^m$, $B_0=2^l$, so $A>B_0$, and denote the three
forward maps by
\[
                    z\longmapsto (Az+D(w))/B_0 .
\]
Their constants $D(w)$ are distinct modulo $B_0$. Otherwise,
as $A$ is odd, two realizing integers would be congruent
modulo $B_0$ and have the same word. For $l=3,m=2$ the
blocks are $011,101,110$. The background $V=011$ fixes
$-10$ and its other phases are $-5,-7$.

Write $\overline F$ for the closure of $F$ in $[0,1]$.
Colour the root interval by zero. Give the four equal children
of an interval of colour $e$ the colours
\[
                         e,\ e,\ 1-e,\ e
\]
in that order. At depth $n$ the closed cells
$[i4^{-n},(i+1)4^{-n}]$ have disjoint interiors.
In a cell missing $\overline F$ place $V$. In every other
cell of colour $e$ place $W_e$. At a shared boundary both
cells are tested. Write $w_i$ for the chosen symbol.
Take the unique realization of the resulting word in
$[2^N,2^{N+1})$. At each depth the only information needed
about $F$ is which closed cells meet $\overline F$.

For $0\le a<b\le1$ and $0\le k\le n$ say the block test
holds on $(a,b)$ if there are a common integer $q$ coprime
to $B_0$ and integers $y_i$ satisfying
\begin{equation}\label{eq:smallblock}
 \begin{gathered}
  |q|<B_0^{\,4^{n-k}},\qquad
  B_0y_{i+1}=Ay_i+qD(w_i),\qquad 2|y_i|<B_0^{\,4^{n-k}}
 \end{gathered}
\end{equation}
for every cell with both endpoints strictly in $(a,b)$.
Only input numerators are bounded. Such a $q$ is nonzero.
Signs are immaterial.

\begin{lemma}[Block test]\label{lem:det}
For every depth the actual integer window just constructed has
$m$ odd inputs in each aligned block and satisfies
\[
              |H(n_i)-N-vi|\le 2l+2\qquad(0\le i\le N).
\]
For any nonprincipal ultrafilter on the depths,
\eqref{eq:smallblock} holds along that ultrafilter for every
fixed $k$ if and only if $F\cap(a,b)=\varnothing$.
In fact in the latter case it holds eventually for each $k$,
and otherwise it fails eventually for some fixed $k$.
\end{lemma}
\begin{proof}
The parity bijection gives the block counts. For any shortcut
prefix with $u_i$ odd inputs, induction on its length gives
\begin{equation}\label{eq:intprofile}
  3^{u_i}n_0\le 2^i n_i,\qquad
  2^i(n_i+1)\le 3^{u_i}(n_0+2^i).
\end{equation}
For the upper bound, remove the first bit $\epsilon$ and use
$2(T(n_0)+2^{i-1})\le3^\epsilon(n_0+2^i)$.
Thus $H(n_i)-(N+\gamma u_i-i)$ lies in $[0,2]$.
Writing $i=lj+r$, $0\le r<l$, we have $u_i=mj+u$ for
$0\le u\le r$. This gives the stated bound.

On an interval missing $F$, all complete interior cells use
$V$. Take $q=B_0-A$ and $y_i=D(V)$. Both bounds hold
eventually. Conversely, the following observation will force a
contradiction in an interval meeting $F$. Suppose that two
strings starting at $i,j$ in the tested cells agree for
$L=4^{n-k}$ symbols. Subtraction gives
\[
            A^L(y_i-y_j)=B_0^L(y_{i+L}-y_{j+L}).
\]
Coprimality and $|y_i-y_j|<B_0^L$ imply $y_i=y_j$.
Whenever two input numerators agree, reduction of the
recurrences modulo $B_0$ forces agreement of the symbols,
since $q$ is invertible there. The output numerators then
agree as well. Agreement must therefore continue for as long
as both strings stay in the tested cells.

Fix $t\in F\cap(a,b)$. If $(a,t)\subseteq F$, choose a
closed cell of some fixed depth $k-1$ strictly inside $(a,t)$.
All its descendants are marked. Its first two quarters
have identical colour strings at depth $n$, each of length
$L$. The first symbol of the third quarter differs from
the first symbol of the second. This contradicts continuation.

Otherwise relative closedness gives a closed cell of some
fixed depth $k-1$ inside $(a,t)$ disjoint from $\overline F$.
It consists of $4L$ copies of $V$ at depth $n$. Compare
the strings beginning at its first and second positions.
Agreement for $L$ terms now forces the symbol to stay $V$
through the cell with index $\lfloor4^n t\rfloor$. For all
large $n$ that cell lies strictly inside $(a,b)$ and is
marked, a contradiction. This also handles isolated points
and arbitrary null closed sets.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:prescribe}]
The height bound gives
$p(t)=(1+vt)\log 2$ and $q((1+vt)\log 2)=t$.
In fact the last crossing of this level differs from $Nt$
by at most $(2l+2+v)/v$ steps for fixed $0<t<1$ and large $N$,
by applying the two height bounds at the crossing and its
successor. In this paragraph the letter $q$ for a rational
denominator will carry a subscript to distinguish it from the
crossing function.

An interval compactly contained in $(0,1)\setminus F$
has only background cells nearby for all large $n$. Its
crossings follow copies of $V$ up to the two partial blocks.
The fixed point $D(V)/(B_0-A)$ and its finitely many phases
give the two rational values required in \eqref{eq:shadow}.
Thus every point of the open complement maps into $U$.

Suppose conversely that a point of $F$ maps into $U$.
Use a single witnessing interval $(c,d)$ from
\eqref{eq:shadow} containing its image. Choose an interval
$(a,b)$ about the given time with closure strictly inside
the corresponding time interval. Start with the two rational
values of height $o_\U(N)$ at $I(c)$ and $I(d)$ supplied by
that witness. Transport the first forwards to the next aligned
cut and the second backwards to the preceding aligned cut.
Both changes cost at most $l$ steps, hence $O_l(1)$ in height.
The maps are invertible and the two new values follow the
same word between the cuts. This uses only the definition of
$U$, independently of the arithmetic results in Sections~2--4.

Here is the denominator argument needed to use the finite
test. Write $r_j$ for the rational at block boundary $j$
between the two outer cuts $j_0,j_1$. Starting from the left,
its reduced denominator divides
$\operatorname{den}(r_{j_0})B_0^{j-j_0}$. Starting from the
right it divides $\operatorname{den}(r_{j_1})A^{j_1-j}$.
Moreover the inverse formula for $j<j_1$ is
\[
 r_j=\frac{B_0^{j_1-j}r_{j_1}-D_{j,j_1}}{A^{j_1-j}},
                         \qquad D_{j,j_1}\in\Z .
\]
For cuts in $[a,b]$ the power of two in the first term clears
the entire two-part of the right denominator, since the
distance to $j_1$ is a positive multiple of $N$ and that
denominator has logarithm $o_\U(N)$. Thus every such
denominator divides the odd part $q_0$ of
$\operatorname{den}(r_{j_0})$. Also
\[
       |r_j|\le |r_{j_1}|+\frac{\max_w|D(w)|}{A-B_0}
\]
by iterating the contracting inverse maps.
Consequently $y_j=q_0r_j$ are integers of uniformly sublinear
logarithmic height there. With $q_0$ they pass
\eqref{eq:smallblock} for every fixed $k$ along $\U$.
Lemma~\ref{lem:det} gives a contradiction. The function $q$
has no jumps, which proves the asserted equality for $G$.
\end{proof}

\paragraph{The limiting fraction with one parameter.}
Retain $d\ge1$, $M\ge3$ and $2,3\in\mathcal P$.
Take $F=(0,1)\cap[0,z]$ with $0\le z\le1$. In the full band,
divide the minimum count over one complex parameter by the
$k$-th power of the number of integer levels. For each of the
three conventions of Theorem~\ref{th:exact} this fraction
tends to $z^k$ whenever $\beta_N\ge0$, $\beta_N\to0$ and
$\beta_N N\to\infty$. Indeed the number of levels is
$vN+O_l(1)$. For the lower bound use an arbitrary nonprincipal
ultrafilter on the depths. Eventually the count at $\beta_N$
dominates that at each fixed positive tolerance. Take the
ultralimit and then send the fixed tolerance to zero, using the
lower bound in the proof of Theorem~\ref{th:exact} with $s=1$.
This works for every such ultrafilter.

For $z<1$ let $j$ be the beginning of the periodic suffix
of copies of $V$. The closed-cell rule gives $0\le j-zN\le l$,
including the case $z=0$ with $j=0$. Every level at least
$H(n_j)$ and below $H(n_N)$ has its last crossing at or after
$j$. A single parameter $x_j(n_j-r_*)$ describes the whole
suffix by
\[
 n_i=x_i^{-1}x_j(n_j-r_*)+r_i^*,\qquad
 r_*=\frac{D(V)}{B_0-A},
\]
where $r_i^*$ runs over the finitely many phases of this
fixed point. Thus a three-term state test excludes the suffix
for large $N$, leaving at most $zvN+O_l(1)$ possible levels.
For $z=1$ the lower bound suffices. If $\mathcal P$ also
contains every prime dividing a numerator or denominator
of a nonzero phase, its signed prime-power expression needs
only coefficients of height zero. Then any nonnegative
$\beta_N\to0$ works, including $\beta_N=0$.

\paragraph{A fixed format at zero tolerance.}
Take $l=3$, $m=2$, $d=1$, $M=3$ and
$\mathcal P=\{2,3,5,7\}$. The word $V=011$ sends
$-10$ to $-5$, then to $-7$ and back to $-10$.
Thus the same format works for every $z\in[0,1]$.
Along $N=3\cdot4^n$, with exactly two odd inputs in each
aligned triple, the minimum fraction over one parameter
tends to $z^k$ in all three conventions even for $\beta_N=0$.
The limit here is an ordinary limit.

\paragraph{Sharpness of the endpoint coefficient.}
The all-odd example in Section~\ref{sec:first}
rules out a universal replacement of $b/\gamma-a$ by $c b-a$
with $c>1/\gamma$, taking $a=N$, $b=\gamma N$ and small
fixed $\tau$, with $M=3$ and $2,3\in\mathcal P$.
This sharpness concerns the two-endpoint
inequality. It leaves open a uniform increase of the
proportion when the minimum is $o(N)$, or in the odd-power
refinement. Strict improvement at almost every cutoff in
Theorem~\ref{th:shortcross} need not by itself give a
positive uniform margin.

\subsection{Why four terms are necessary}\label{sec:sharp}

In \eqref{eq:collision}, eliminating one common parameter costs
four terms. Could a higher degree compensate for one fewer term?
The periodic word $011$ gives a counterexample once we put a
long even prefix before it.

\begin{theorem}[Three terms without parameters]\label{th:three}
Fix a finite prime list $\mathcal P$ containing $2$ and $3$.
Choose a prime $\ell>3$ outside $\mathcal P$. For positive
multiples $m$ of three, take
\[
   N=2m,\qquad n_0=2^m\big((2\ell)^m-10\big),\qquad
   a=H(n_m),\qquad b=H(n_N).
\]
For every nonprincipal ultrafilter on these windows,
\[
       A\cap G=\varnothing,\qquad
       g=0,\qquad w=\gamma/3-1/2>0 .
\]
Yet for each of the three counting conventions, every fixed
degree bound $d\ge1$ and every term bound $1\le M\le3$,
\begin{equation}\label{eq:fullthree}
       L_{k,0}=w^k\quad(k\ge1),\qquad
       \lim_{k\to\infty}L_{k,0}^{1/k}=w .
\end{equation}
On these same windows, for $d\ge1$, $M\ge3$ and $k\ge1$,
one common parameter gives $L_{k,1}=0$. In fact the finite
count vanishes for the choice $2^m(2\ell)^m$ whenever
$\beta N\ge\log7$.
\end{theorem}

\begin{proof}
\emph{The window.}
Put $Z=(2\ell)^m$ and extend $r_0=-10$, $r_1=-5$, $r_2=-7$
periodically with period three. The initial $m$ steps are
even and lead to $Z-10$. For $0\le t\le m$ put
\[
    u(t)=\lfloor 2t/3\rfloor,\qquad
    V_t=3^{u(t)}2^{-t}Z,\qquad
    X_t=2^{m+t}3^{-u(t)},\qquad C=10\cdot2^m .
\]
Then
\begin{equation}\label{eq:threewindow}
    n_{m+t}=V_t+r_t,\qquad x_{m+t}=X_t,\qquad
    s_{m+t}=C+r_tX_t .
\end{equation}
Indeed, $V_t$ is an even integer for $t<m$. The phases
$r_t$ therefore determine the successive parities $011$,
and the corresponding affine branches send $r_t$ to $r_{t+1}$.
Induction gives the first two formulas. The last follows
from $X_tV_t=2^m Z$ and the definition of $s_{m+t}$.
The even prefix matters here. Starting directly at $Z-10$
would give the three-term relation $s_t-r_tx_t-10=0$.

The initial bit height is $O(N)$. Uniformly on the suffix,
\[
 H(n_{m+t})=m\Lg(2\ell)+(2\gamma/3-1)t+O(1).
\]
The level $a$ is attained at the midpoint, even though
the next step descends. Since $n_N=3^{2m/3}\ell^m-10>n_m$,
the band is valid and has the asserted limiting width.
The last crossings of interior levels are in the suffix.
Between any two such crossings the affine word carries
one of the three phases to another. Their bounded heights
witness \eqref{eq:shadow}, so $A\subseteq U$.

\emph{Typical dates.}
Fix $k$ and work at scale $H=N$. For almost every tuple
$(h_1,\ldots,h_k)\in A^k$, the numbers
$1,\sigma_1,\ldots,\sigma_k$, where $\sigma_j=q(h_j)$,
are linearly independent over $\Q$. Indeed $q$ is strictly
increasing on the band. For each rational relation involving
a nonzero coefficient of $\sigma_j$, fixing all the other
levels leaves at most one possible $h_j$. Apply Fubini and
take a countable union.

Consider any dates $m+t_j$ with normalized times tending
along $\U$ to these $\sigma_j$. The linear profile on the
suffix gives $1/2<\sigma_j<1$ and continuity of $q$ there.
In particular $0<t_j<m$ along $\U$.
Write $V_j,X_j,r_j$ for the corresponding classes of
$V_{t_j},X_{t_j},r_{t_j}$, so $r_j\in K^\times$. We have
\[
 w_2(V_j)=(1-\sigma_j)\log2,\quad
 w_2(C)=\tfrac12\log2,\quad
 w_2(X_j)=\sigma_j\log2 .
\]
It follows separately that $V_1,\ldots,V_k$ and that
$C,X_1,\ldots,X_k$ are algebraically independent over $K$.
Within each family, distinct monomials have distinct
two-adic weights, so a nonzero polynomial has a unique
term of least weight. Translation by the $r_j$ preserves
the first independence assertion.

\emph{State tests.}
We first record a consequence of Lemmas~\ref{lem:monomials}
and~\ref{lem:unrestricted}. In a vanishing sum of prime-power
products with coefficients in $K$, the terms in each class
modulo $K^\times$ sum to zero. First group modulo $L^\times$
and apply Lemma~\ref{lem:unrestricted}. Divide each group by
one of its products. The resulting ratios belong to $L^\times$
and are units outside a fixed finite set of places. Now apply
Lemma~\ref{lem:monomials}. This order allows unbounded exponents
in the original products.

Suppose a state test with at most three terms and no parameters
gives a relation
\[
       \sum_\nu c_\nu U_\nu
            \prod_j(V_j+r_j)^{\delta_{\nu j}}=0,\qquad
             c_\nu\in K^\times ,
\]
with each $U_\nu$ supported on $\mathcal P$. Expand the products
and absorb the phase factors into the small coefficients.
A term of total degree $e>0$ in the $V_j$ has a prime-power
product whose ratio to that of any constant term has order
$me$ at $\ell$. The ratio has logarithmic height at least
$me\log\ell$ and cannot belong to $K^\times$. Thus the
constant parts alone satisfy
\[
                 \sum_\nu c_\nu U_\nu
                        \prod_j r_j^{\delta_{\nu j}}=0 .
\]
These are at most three nonzero terms. No class can consist
of a single term, so all the $U_\nu$ lie in one class modulo
$K^\times$. Dividing by one of them gives a polynomial over
$K$ in the states $V_j+r_j$. By independence this polynomial
is identically zero, as was the original test.

\emph{Inverse prefix tests.}
Here the coefficients already lie in $K$. By independence
of $C,X_1,\ldots,X_k$, it suffices to work in the polynomial
ring over $K$ in these variables, with the $2k$ linear forms
\[
                       X_j,\qquad C+r_jX_j .
\]
Choose any set of at most two forms. We can make precisely
those forms zero. If both forms at one index are chosen, set
$C=X_j=0$ there and all other $X_i=1$. Otherwise set $C=1$.
At each chosen index take $X_j=0$ or $X_j=-1/r_j$ as required.
At the remaining indices avoid these two values.

Collect like monomials in the observations. Among at most
three distinct exponent vectors, we can select at most two
coordinates whose simultaneous minima pick out one vector.
For a single vector take no coordinates. Otherwise choose a
coordinate on which the vectors differ. If any coordinate
has a unique minimum, it suffices. In the remaining case two
vectors minimize the chosen coordinate. Choose a second
coordinate distinguishing them. Its minimum is also attained
at least twice, hence by exactly one of the first two vectors
and the third.

Divide out the common powers of the selected forms, then
make precisely those forms zero. Only the term with the
selected exponent vector survives. Its coefficient is
nonzero, ruling out the proposed polynomial identity.

\emph{Return to the counts.}
For every $\beta_N\to_\U0$, both tests thus pass along $\U$
at the typical tuples, with all the allowed perturbations.
Indeed the limiting times are unchanged by bracketing and
moving the dates and are pairwise distinct. Any sequence of
failing tests would have, along $\U$, a fixed monomial pattern
and a fixed nonzero coefficient position after collection.
The bounded-height rational factors would give coefficients
in $K$, contradicting the two preceding arguments.

Apply the compact box argument of Theorem~\ref{th:shortfinite}
to the full-measure set of typical tuples, in bit units.
The normalized count has lower limit at least $w^k$ along
$\U$, and all grid tuples together give the same upper bound.
If $L_{k,0}<w^k$, the diagonal choice at the start of the
proof of Theorem~\ref{th:exact} would give a sequence
$\beta_N\to_\U0$ violating this bound. This proves
\eqref{eq:fullthree}.

\emph{Adding one parameter.}
Take $z=2^m Z$. By \eqref{eq:threewindow} every exact
crossing in the band, at date $m+t$, satisfies
\[
                  n_{m+t}-X_t^{-1}z-r_t=0 .
\]
The multiplier $X_t^{-1}$ uses only $2$ and $3$. The exact
crossing has odd input. Since $V_t$ is even for $t<m$, the
only possible phases are $-5$ and $-7$. Thus the same $z$
excludes every tuple once $\beta N\ge\log7$. All three
conventions test the exact dates. For each fixed $\beta>0$
this bound holds eventually, giving $L_{k,1}=0$.
\end{proof}

Combining Theorems~\ref{th:exact} and~\ref{th:three}, for each
fixed $d\ge1$ and $\mathcal P$ containing $2,3$, the formula
\eqref{eq:arity} with $s_k=0$ holds for all admissible sequences
of windows if and only if $M\ge4$.

\section*{Formal verification and reproducibility}

The Lean~4 development covers all 20 numbered statements.
A statement can use several declarations, including a
specialization of a more general result. Two external theorems
are formalized as propositions in \texttt{Crossings.External}.
They are passed as explicit arguments where needed. Their
proofs are external to this project.

The first input, \texttt{Schlickewei}, is the rational
Subspace Theorem in \cite[Theorem~2.3]{Bilu}. It uses rational
linear forms in arbitrary dimension at least two and any
finite set of places containing infinity. A finite union of
proper rational subspaces is enlarged to a finite union of
rational hyperplanes. The second, \texttt{NewtonPuiseux},
is the characteristic zero splitting theorem of
\cite[Theorem~1.9]{NP}. For a nonconstant monic polynomial over the
power series ring of an algebraically closed field, separable
over its fraction field, it gives splitting after one
substitution $T\mapsto T^m$, $m>0$. Lean handles the
constant case separately.

The results of Section~\ref{sec:arith},
Lemma~\ref{lem:unit}, Propositions~\ref{prop:shortpack}
and~\ref{prop:shortpower}, and Theorem~\ref{th:three} use only
the first input. Theorem~\ref{th:prescribe} and
Lemma~\ref{lem:det} use neither. The proofs of the other
numbered results use both.
In particular the second input enters through
Lemma~\ref{lem:algshort} when separating classes of times.
The fixed-start criterion with threshold $1/7$ is independent
of both inputs.

In \texttt{Crossings.Arithmetic.Scale} the proof of
\texttt{transport} constructs the rational linear forms and
performs the primitive scaling. The proof of \texttt{gap}
builds the derivations, the ramified expansions at both ends
of each variable and the finite-dimensional trace spaces.
In \texttt{Crossings.Geometry.Window}, the declarations
\texttt{last\_crossing\_sequences} and \texttt{pair\_maximal}
together prove Theorem~\ref{th:shortcross}. The first starts
from the growth conditions on the scale, the durations and
the positive initial states. It uses the actual affine word
between the last sublevel dates and quantifies over every
choice of dates with the same normalized times. The proof
also gives the class decomposition and simultaneous Cantor
selection. The second declaration uses only pairs to rule out
extra levels. It needs neither external input. Dependence on
a discarded interval is proved separately for the two
observations. The declaration \texttt{measured\_levels} proves
the measure estimates including the even-step contribution
with the Subspace Theorem alone.

The finite tests are represented by bounded lists of terms,
with unused slots padded by zeros. Lean checks nonvanishing of
the specialized polynomial, so cancellation between terms with
the same observation monomial is allowed. Common parameter
lists can be replaced by sets of bounded cardinality, since
repetitions are permitted. For the finite lower bounds Lean
requires the dates to remain distinct after every allowed
move, as permitted in Section~\ref{sec:first}. The proofs in
\texttt{Crossings.Finite} include the passage to uniform finite
bounds, the minimum over actual complex parameters and the
three sampling clocks.
Theorem~\ref{th:shortfinite} is
\texttt{finite\_trajectories\_endpoint}. Its time estimate
and Corollary~\ref{cor:shorttime} use the same lower bound
on the terminal height. For Theorem~\ref{th:exact},
\texttt{optimal\_windows} supplies one profile for all three
counts. The proofs of \texttt{component\_bounds} and
\texttt{arity\_limit} work with that profile. The upper bounds
from the four-term test and the two finite vanishing assertions
use neither external input. In particular,
\texttt{Mode.arity\_zero\_three} proves the three-term bound
for every parameter vector without a condition on the primes.
For Theorem~\ref{th:prescribe}, the proof in
\texttt{Crossings.PrescriptionBridge} identifies the surviving
set of the constructed integer trajectory with the prescribed
set in level coordinates. The subsequent one-parameter limit
and its example with three-step blocks are proved in
\texttt{Crossings.Tail}. Their lower bound uses both inputs.

In \texttt{Crossings.Sharp}, the proof of
\texttt{three\_term\_counterexample} constructs the windows
of Theorem~\ref{th:three} and evaluates all three counts.
The state argument uses the Subspace Theorem alone.
The inverse prefix argument and the explicit one-parameter
test in \texttt{one\_parameter\_finite} use neither input.
The proof of \texttt{necessary} rules out universal recovery with fewer
than four terms. The equivalence \texttt{recovery\_iff}
also uses Newton--Puiseux for sufficiency.

The project fixes Lean~4.36.0 and Mathlib~v4.36.0.
The file \texttt{verification.md} links the results to the
declarations and records normalizations and proof differences.
The build and audit commands are in \texttt{README.md}.
The axiom audit permits only \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.
A separate check compares the two inputs with their expanded
formulas and checks the premises of the main declarations.
The file \texttt{Interfaces.lean} derives concrete versions
of the results. In particular \texttt{optimal\_vectors} and
\texttt{arity\_vectors} give the two recovery formulas in
Theorem~\ref{th:exact} with minima over complex vectors.
The checks \texttt{positive\_three}, \texttt{failure\_at\_three}
and \texttt{four\_exactly} cover the positive-tolerance bound,
the counts with an empty parameter set and the sharp threshold.
Interpreting these statements and comparing them with the
paper and the cited sources still requires mathematical
judgment. The accompanying finite calculations are independent
checks on examples.

\section*{Use of artificial intelligence}

Yakun Wang initiated and directed this project and provided
feedback throughout. Inspired by the constructions of the
hyperreal and surreal numbers, he proposed recording the
arithmetic history of a Collatz trajectory beyond its current
state and step count. He asked which features of that history
could be retained in a scaling limit.

The mathematical framework of this paper and several of its
main results emerged from discussions between the author and
OpenAI's GPT-6.2 and GPT-6.3 models. The framework combines
real limits of normalized heights with the study of algebraic
independence over fields that depend on the scale. The models
substantially developed the initial ideas and carried out much
of the subsequent work, including constructing, drafting, and
reviewing the mathematical proofs, formalizing the results in
Lean, preparing the finite checks, and revising the manuscript.

Lean proofs have been completed for all numbered mathematical
results in this paper, with the two external theorems specified
above taken as explicit inputs where needed. The author has not
independently checked every step of the informal proofs.

\end{document}